\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\usepackage[a4paper,margin=25mm,headheight=15pt,headsep=7mm]{geometry}
\definecolor{ink}{HTML}{153654}\definecolor{sea}{HTML}{006D70}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={Optimal triples for noisy moment recovery},pdfauthor={Atsuo Sadahiro}}
\newtheorem{thm}{Theorem}
\newcommand{\osc}{\operatorname{osc}}\newcommand{\R}{\mathbb R}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\newcommand{\sub}[1]{\subsection*{\color{sea}#1}}
\newcommand{\dd}{\mathrm d}
\begin{document}
{\color{sea}\sffamily\bfseries OPTIMAL RECOVERY \quad / \quad MOMENT SELECTION}\par
\vspace{3mm}
{\color{ink}\LARGE\bfseries Optimal triples for noisy moment recovery\par}
{\large A common transition law for two degree bands\par}
\vspace{2mm}
Atsuo Sadahiro \quad \href{https://orcid.org/0009-0007-0245-0426}{\small ORCID 0009-0007-0245-0426}
\sub{Abstract}
We estimate moment $m+1$ of a probability law on $[0,1]$ from at most three raw moments chosen in advance among orders $1,\ldots,m$. Each observation has deterministic error at most $\varepsilon$. On two specified degree bands for $m\ge6000$, we construct a pair of orders and a contact noise level. At contact, the better of orders one and two captures asymptotically all the reduction in minimax error attainable by observing every lower moment. Adding the adjacent high order gives no reduction. As noise moves away from contact in a band-dependent direction, the adjacent order takes over exactly once in a local interval. The switching distance divided by $\sqrt{2mG}$, with $G$ the leading gain over the pair, converges from below to the same constant on both bands (approximately $0.06444553187327$). In a wider interval, a computer-assisted classification finds seven ties between the low orders among eligible $6000\le m<10^{300}$. Five alter the optimum.
\sect{What is gained by a third observation?}
Let $\mu$ range over Borel probability measures on $[0,1]$. Write $\mu_k=\int_0^1 X^k\,\dd\mu(X)$, with $\mu_0=1$. For a predetermined set $J\subseteq[m]=\{1,\ldots,m\}$ define
\[
 R_J(\varepsilon)=\inf_{A:\R^J\to\R}\ \sup_{\mu,\ |\eta_k|\le\varepsilon}
 \left|\mu_{m+1}-A((\mu_k+\eta_k)_{k\in J})\right|,
 \qquad R_3^*=\min_{|J|\le3}R_J .
\]
The errors may have arbitrary joint signs. Our comparison uses $R_{[m]}$, the best error with every lower moment. The baseline is a specified pair $B=\{j,m\}$. The result controls the ratio of two improvements over $B$, a finer comparison than the ratio of the errors themselves.

\textbf{Main conclusion.} On the branches specified in Section 2, a computable $i\in\{1,2\}$ satisfies
\[
\frac{R_B-R_{B\cup\{i\}}}{R_B-R_{[m]}}\longrightarrow 1 .
\]
At contact the adjacent high order leaves the error of $B$ unchanged. Theorem \ref{stable} gives a two-sided noise interval and a unique crossing within it. Theorem \ref{limit} removes the upper cutoff for the transition between the two classes of designs.

\textbf{Scope.} Theorems \ref{main} and \ref{limit} have no upper degree cutoff. Theorem \ref{exact} identifies the optimal index at contact through a finite separation check. Theorem \ref{census} counts changes in the enlarged local window. A tie between low orders affects the optimum only while those orders still compete for the minimum.

\textbf{Relation to earlier work by the author.} In \cite{pred} the known moments form a consecutive prefix and the loss is prediction regret with optional sampling. In \cite{states} the number of states refers to a certificate in a noise-adaptive recovery problem. Here the budget limits the number of raw moments selected before the data are observed. Neither prior result is used as a lemma.

\newpage
\sub{What changes when the observation orders are free?}
For a polynomial $p(x)=c_0+\sum_{k=1}^m c_kx^k$, let $s(p)$ count its nonzero coefficients of positive order. Equation (\ref{dual}) below gives, for $\varepsilon>0$,
\[
 R_3^*(\varepsilon)=
 \min_{\deg p\le m,\ s(p)\le3}
 \left\{\|x^{m+1}-p(x)\|_{\infty,[0,1]}+
 \varepsilon\sum_{k=1}^m |c_k|\right\}.
\]
Indeed, for fixed nonconstant coefficients the optimal constant centers the residual between its maximum and minimum. The resulting uniform error is half the oscillation. Taking the minimum over all permitted supports gives the identity. The constant is free because the mass is known. Thus changing $\varepsilon$ alters the coefficient cost even when the observation budget stays fixed.

\textbf{Moment information.} For exact generalized moments in a Chebyshev system, principal representations extremize an additional integral under the hypotheses of Dette and Schorning \cite[Lemma 2.1]{ds}. Bertsimas and Popescu \cite{bp} bound event probabilities from moment information. Here both the observed values and the compatible probability laws enter a worst-case radius. The design variable is a set of exponents. Counting atoms in an extremal law answers a different question from counting observations.

\textbf{Approximation and errors.} Newman and Rivlin \cite{nr} study approximation of a monomial on $[-1,1]$ by lower-degree polynomials. Wu and Yang \cite{wy} use polynomial approximation and moment matching to estimate unseen support. Klivans and Meka \cite{km} and Gollakota, Klivans and Kothari \cite[Theorem 3.2]{gkk} relate moment matching to polynomial bounds, the latter allowing discrepancies with coefficient costs. Ettehad and Foucart \cite{ef} treat deterministic observation errors in optimal recovery. We use these duality principles as background. Theorem \ref{main} compares two \emph{gains} above a common pair, with and without a support budget. A small relative error in the radii alone need not control this ratio.

\textbf{Different losses.} Pham Ngoc \cite{pn} studies statistical recovery of a density from noisy power moments under smoothness assumptions. Musco et al.\ \cite{musco} bound Wasserstein error using noisy Chebyshev moments. Our loss concerns one raw moment for an arbitrary probability measure. Changing polynomial bases generally changes both the number of measured coordinates and their error set.

\textbf{Changes of support.} Rosset and Zhu \cite{rz} study when regularized coefficient paths are piecewise linear. Here the changing objects are competing optimal values under a discrete support constraint. We derive the local scale and common coefficient in Theorem \ref{limit} from the contact equations. Theorem \ref{census} additionally checks whether a crossing occurs before the central design takes over. Our arithmetic analysis uses the determinant method reviewed in \cite{bl}. We make no priority claim for that method or for the fixed-support duality.
\newpage
\sub{Reading the transition results}
\textbf{Which orders compete?} Section 2 assigns an eligible degree $m$ to a band and defines a noise level $E/2$ by the contact equations. The pair $B=\{j,m\}$ contains one of two adjacent orders $a,a+1$. There are three ways to complete this pair that matter locally. The low extensions $J_1$ and $J_2$ add order one and order two, respectively. The central triple $J_c=\{a,a+1,m\}$ adds the missing neighbor.

\sub{Two directions for the same transition}
Write the perturbed noise bound as $E_z/2$. The coordinate $b=E_z-E$ increases with physical noise. The coordinate $z=\nu b$ increases toward the central transition on both bands. In Sections 2--5 the letter $z$ instead denotes the integration variable $X^m$. Section 6 introduces the noise coordinate.

\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Band & $j$ & $\nu$ & Added order in $J_c$ & As $z$ increases\\
\midrule
Q & $a$ & $-1$ & $a+1$ & noise decreases\\
P & $a+1$ & $+1$ & $a$ & noise increases\\
\bottomrule
\end{tabular}
\end{center}

\textbf{Example.} Start at contact and follow increasing $z$. At $m=6002$ on Q, the switch replaces order 2 by 2022 while retaining 2021 and 6002. At $m=6067$ on P, it replaces order 2 by 2043 while retaining 2044 and 6067. The distance in the original noise bound is $\Delta\varepsilon=z_*/2$ in each case.

\begin{center}
\small
\begin{tabular}{@{}crccr@{}}
\toprule
Band & $m$ & At contact & After the switch & $\log_{10}\Delta\varepsilon$\\
\midrule
Q & 6002 & $\{2,2021,6002\}$ & $\{2021,2022,6002\}$ & $-2607.124921$\\
P & 6067 & $\{2,2044,6067\}$ & $\{2043,2044,6067\}$ & $-2348.001641$\\
\bottomrule
\end{tabular}
\end{center}
The last column rounds the enclosures in \texttt{check/switch.csv} to six decimal places. These tiny distances explain why the analysis compares gains directly.

\sub{When does a tie change the optimum?}
Theorem \ref{limit} compares the better low extension with $J_c$ for $|m^2 b|\le 10^{-6}$, with no upper cutoff on eligible degrees. Theorem \ref{exchange} compares the two low extensions with each other. Equality of their leading scales gives a candidate location. Theorems \ref{tie}--\ref{location} determine how the actual equality of gains relates to this location.

Theorem \ref{census} widens the interval to $|m^2 b|\le 5\cdot10^{-4}$ and restricts the degree to $6000\le m<10^{300}$. In increasing $z$ order, five low ties occur while both low extensions are optimal. The other two occur after $J_c$ has already taken over. This distinction accounts for the difference between seven ties and five degrees with two changes of optimum.
\newpage
\sect{The contact equations and the gain formula}
Put $h=1/m$, $z=X^m$, $E=2\varepsilon$. The unknown law in $z$ is again arbitrary. Set
\[
 r_*=0.3365065785873896\ldots,\quad a=\lceil r_*m+0.512\rceil,\quad
 d=a-r_*m,\ r=ah,\ j=a+t,\ s=jh.
\]
The implicit definition of $r_*$ below takes precedence over its decimal expansion.
\begin{center}
\begin{tabular}{cccc}
\toprule Branch & $t$ & allowed $d$ & baseline $B$\\\midrule
Q&0&$[1.28,1.30]$&$\{a,m\}$\\
P&1&$[1.40,1.42]$&$\{a+1,m\}$\\\bottomrule
\end{tabular}
\end{center}
For $0<x<y<1$ and $0<p,q<1$, define
\[
 f(z)=z(z^h-1)/h+u z^s-vz,\qquad D(l)=1-p+p x^l-q y^l\quad(l>0).
\]
Thus $D$ is the difference of the moments of $(1-p)\delta_1+p\delta_x$ and $q\delta_y+(1-q)\delta_0$. Solve for $(x,y,u,v,p,q,E)$ on the local branch
\begin{align}
 f(x)=f(1),\quad f(y)=0,\quad f'(x)=f'(y)=0, \label{eq:f}\\
 D(r)=-E,\qquad D(1)=E,\qquad [D(r+h)-D(r)]/h=0. \label{eq:d}
\end{align}
At $h=0$ use $z\log z$ and $D'(r)$ in the two quotients and impose $1-q=E$ to solve also for $r=r_*$. The root is near
\[
 (0.027666,0.477029,0.922316,0.766995,0.498809,0.927410,0.072590,0.336507).
\]
For each allowed degree take the noise level $\varepsilon=E/2$ from these equations. Define
\[
 M=1-q,\quad T_i=\frac{D(ih)-E}{M},\quad
 w_1=T_1,\quad w_2=\sqrt{\max(T_2,0)},\quad w=\max(w_1,w_2).
\]
\begin{thm}[Sparse gain]\label{main}
For $m\ge6000$ in either indicated band, choose any $i$ attaining $w$. Set $G=Mhu w^j/2$ and $\eta=m^{-m/100}$. Then
\begin{align*}
 2R_B&=h(u-v)+E(hu+1+hv)=2R_{\{a,a+1,m\}},\\
 (1-\eta)G\le R_B-R_{B\cup\{i\}}&\le R_B-R_3^*\le R_B-R_{[m]}\le(1+\eta)G .
\end{align*}
Here $G>0$ and $14h<w\le\sqrt h$.
\end{thm}
The scale $w$ is in the original $X$ coordinate. The new atom in the transformed coordinate is near $w^m$. The choice of $i$ maximizes the displacement forced by one observation. Theorem \ref{exact} below proves when the displacement test gives strict optimality.

\newpage
\sect{Certificates and regularity}
\sub{A minimax identity}
Let $D_{\mu,\nu}(l)$ denote the difference of $z^l$ integrals of two probability laws in the transformed coordinate. We have
\begin{align}
 2R_J&=\max_{|D_{\mu,\nu}(kh)|\le E,\ k\in J}D_{\mu,\nu}(1+h)\notag\\
 &=\min_c\left\{\osc_{[0,1]}\left(z^{1+h}-\sum_{k\in J}c_kz^{kh}\right)
                  +E\sum_{k\in J}|c_k|\right\}. \label{dual}
\end{align}
Here $\osc$ is maximum minus minimum. Two laws can give the same data precisely when their error boxes intersect. Taking the midpoint of the possible target interval for each data vector proves the first equality. For the second, the moment differences form a compact convex set. The origin is strictly feasible for $E>0$. Lagrange duality for the box constraints gives the absolute-value penalty, and maximizing the residual difference over two laws gives its oscillation. The penalty ensures attainment.

For clarity, a feasible signed pair with target difference $T$ and any residual $P$ built with coefficients $c$ give
\[
 T\le 2R_J\le \osc P+E\|c\|_1 .
\]
Equality at both ends follows when the positive and negative laws are supported respectively on maxima and minima of $P$ and $D_{\mu,\nu}(kh)=E\,\mathrm{sign}(c_k)$ for every nonzero coefficient. Indeed, subtracting $T$ from the right side leaves the nonnegative oscillation slack plus $\sum_k (E|c_k|-c_kD_{\mu,\nu}(kh))$. In particular a feasible pair gives an upper bound on improvement over a fixed baseline, while a trial residual gives a lower bound.

Take $c_j=-hu$, $c_m=1+hv$. The residual $F=hf$ has minima at $0,y$ and maxima at $x,1$. Indeed $f''(z)=(1+h)z^{h-1}-us(1-s)z^{s-2}$ changes sign at most once; the two zeros of $f'$ are simple and its initial sign is positive. Since $u>v>0$, (\ref{eq:f}) gives the asserted ordering. The pair defining $D$ attains the bound, including the constraint at the adjacent order by (\ref{eq:d}). This proves the exact identity in Theorem \ref{main}.

\sub{Regularity and numerical margins}
For the limiting root the seven-variable Jacobian of (\ref{eq:f})--(\ref{eq:d}) is invertible. The analytic implicit function theorem applies uniformly for $r=r_*+dh$ on the two compact bands. In particular $E/2\to0.03629503131453595\ldots$. With stars indicating limits, implicit differentiation gives
\[
 M T_i=h(b_t+Ld+i\ell)+O(h^2),\quad
 \ell=p_*\log x_*-q_*\log y_*,\,
 L=\partial_r(1-q-E)|_*,\, b_t=\partial_h(1-q-E)|_* .
\]
The partial derivatives are along the seven equations. We obtain $\ell\simeq-1.10305950$, $L\simeq1.23245693$, $b_0\simeq0.62211286$, $b_1\simeq0.47356225$. The interval checks in Section 4 give, for all allowed $m$,
\[
 14h<T_1<17h,\qquad |T_2|<h,\qquad T_3<-13h .
\]
Thus $14h<w\le\sqrt h$ for these degrees. Both bands recur infinitely often: irrational rotations are dense, while a rational $r_*$ has denominator greater than 100 by the root enclosure. Its grid then meets both intervals of length $0.02$.

\newpage
\sect{Finite certificates for the gain}
\sub{Uniform bounds on the contact branches}
We give the numerical margins and their verification before the proof. All decimals in inequalities are rational endpoints. The script \texttt{finite.py} checks the two closed $d$ bands in 20 cells each with $h\in[0,1/6000]$. In addition to the bounds on $T_i/h$ it gives
\begin{align*}
 .027<x<.029,\quad .47<y<.49,\quad .91<u<.94,\quad .75<v<.79,\\
 .49<p<.51,\quad .92<q<.93,\quad .07<E<.075,\quad
 .336<r\le s\le r+h<.338 .
\end{align*}
Write $b(l)=(x^l-1,-y^l,plx^{l-1})$. Two matrices used below are
\[
 J=\begin{pmatrix} b(r)\\ b(1)\\ (b(r+h)-b(r))/h\end{pmatrix},
 \qquad C=\begin{pmatrix}x^s-1&x-1\\ y^s&y\end{pmatrix}.
\]
Their inverse maximum row sums are below 100 and 10 respectively. For the last row of $J$ enclose each derivative on $[r,r+h]$. The remaining checks are
\begin{align*}
 D''(l)>1\quad (.30\le l\le.36),&\qquad D'(l)>.1\quad (.99\le l\le1),\\
 -1000<f''(z)<-.1\quad (.025\le z\le.031),&
 \qquad .1<f''(z)<1000\quad (.46\le z\le.50).
\end{align*}
Also $f'(z)>.1$ on $[.99,1]$ by $(z^h-1)/h\ge\log z$.

\textbf{How the enclosures are obtained.} Denote the seven left sides, with constants transferred, by $\Phi$. At the limiting root invert the seven-variable Jacobian to get $U$. For each parameter box use a quadratic predictor $P(h)$: cancel the first and second coefficients successively using $-U$. The constant residual vanishes by definition. The routine \texttt{branch} in \texttt{uniform.py} evaluates the remainder $\Phi(P)/h^3$ by interval Taylor arithmetic, including the exponential quotient extended at zero. It finds a positive vector $v_0$ satisfying componentwise
\[
 |U\Phi(P)/h^3|+|I-U\Phi_z(P+h^3[-v_0,v_0])|v_0<v_0 ,
\]
where $z$ in $\Phi_z$ denotes all seven unknowns. This is a contraction in the weighted maximum norm. The resulting box encloses the exact solution. For $T_i/h$ cancel the zero constant term before evaluating the quotient. No lower cutoff on positive $h$ is required.

\textbf{Bookkeeping.} Put $\lambda=w^{j/8}$, $\eta=m^{-m/100}$ and $H=Mhu\lambda^8=2G$. We have
\[
 \lambda\le m^{-m/48},\quad 10^{20}m^{12}\lambda<\eta,\qquad
 .06h\lambda^8<H<h\lambda^8 .
\]
Indeed $j>m/3$, $w\le\sqrt h$ and $\lambda/\eta\le m^{-65}$. These estimates absorb the polynomial factors below.

\newpage
\sub{A feasible pair for every lower moment}
We first bound the maximum possible gain from above. Put $W=w(1+\lambda)$ and move the negative atom at zero to $W^m$. Keep $y$ fixed. The moment difference becomes
\[
 D_c(l)=1-p'+p'(x')^l-q'y^l-(1-q')W^{ml}.
\]
Set $(p',q',x')=(p,q,x)+\Delta$ using the single linear solve
\[
 J\Delta=M\big(W^a,W^m,(W^{a+1}-W^a)/h\big)^\top .
\]
Since $(1+\lambda)^m\le1+2m\lambda$ and $w\ge h$, we have $W^a\le2m\lambda^8$ and $\|\Delta\|_\infty\le\gamma=1000m^2\lambda^8$. The corrected weights are probabilities and $x'\in[.025,.031]$.

At each $l=r,r+h,1$ the first-order change cancels the displacement term at the original weights. At fixed $l\in[h,1]$ the gradient of $1-p+px^l-qy^l$ has sum norm below 50 and every second partial is bounded by 2000 on the correction segment. Thus
\[
 |D_c(l)-D(l)|\le e_0=10^5\gamma^2\quad(l=r,r+h,1).
\]
Indeed the quadratic remainder is at most $9000\gamma^2$, and the new weight contributes at most $\gamma W^a$. On the whole grid $D_c(l)=D(l)-MW^{ml}+\xi_l$ with $|\xi_l|\le 51\gamma$.

\textbf{All other grid constraints.} At $k=1,2$, $W^k-T_k\ge\lambda w^k$, so $D_c(kh)\le E$ since $.07\lambda h^2>51\gamma$. On $3h\le l\le1-h$, $D$ attains its maximum at an endpoint: its derivative changes sign once from negative to positive, with the zero in $(r,r+h)$. The endpoint margins are at least $13Mh$ and $.1h$. For lower bounds in $[.30,.36]$ outside the two touching grid points, convexity gives
\[
 D(l)+E\ge (l-r)(l-r-h)/2\ge h^2 .
\]
This follows by subtracting the quadratic on the right and extrapolating the zero secant. Here $W^{ml}\le(2\sqrt h)^{.30m}<h^3$. Outside this interval the same endpoint estimates at $.30,.36$ and monotonicity give $D(l)+E>.0002$. For $k\ge3$ subtract at most $.08(2\sqrt h)^3+51\gamma<.0002$. For $k=1,2$ use $D(kh)\ge E-Mh$ and $W<.026$.

The upper and lower tests use different parts of the grid. For $k=1,2$ the identity $D(kh)=E+MT_k$ gives the upper slack $M(W^k-T_k)$ before the correction. Its lower bound uses $w\ge h$ and remains valid when $T_2<0$. For the other noncontact orders the correction $51\gamma$ is smaller than both $.1h$ and $h^2-h^3$. No division by a low moment excess is needed.

Finally mix each law with the same point mass, retaining fraction $E/(E+e_0)$ of each original law. All differences scale by that fraction. The target loss due to mixing is at most $e_0/E$. This step closes all constraints without requiring exact nonlinear root restoration.

\newpage
\sub{Cost of the correction}
Write $A=h(u-v)$ and $F=hf$. For the corrected pair before mixing, the loss in the residual pairing equals $p'[A-F(x')]+(1-q')F(W^m)$. The two active baseline coefficients have absolute sum below 2, so the observation terms add at most $2e_0$. Since $F'(x)=0$ and $F(W^m)\le huW^j$, the preceding feasible pair proves
\begin{align*}
 2(R_B-R_{[m]})&\le 500h\gamma^2+(M+\gamma)huW^j+2e_0+e_0/E\\
 &\le H(1+15\gamma)(1+2m\lambda)+10^7\gamma^2
 \le H(1+\eta).
\end{align*}
The additive term divided by $H$ is below $2\cdot10^{14}m^5\lambda^8$. Together with $15\gamma+2m\lambda+30m\lambda\gamma$ this is below $10^{20}m^{12}\lambda<\eta$.

\sub{An explicit dual polynomial for three observations}
For an index attaining $w$ put $n=j/i$, $c=hu n w^{j-i}$ and $K=hu(n-1)w^j$. Use the perturbed residual
\[
 P(z)=F(z)+L(z),\qquad L(z)=\alpha z^s+\beta z-cz^{ih},\qquad
 C\binom{\alpha}{\beta}=\binom{c(x^{ih}-1)}{cy^{ih}-K}.
\]
Thus $P(x)=P(1)$ and $P(y)=-K$. We have $0<K<c\le m^2\lambda^8$, $|\alpha|,|\beta|\le20c$ and $|L|\le41c$. The coefficient signs at $s,1$ are unchanged. The purpose of the offset $-K$ is to equalize the interior minimum with the minimum suggested by the new low power near zero.

\textbf{Control near zero.} On $0\le z\le w^{m/2}$ put $X=z^h$. Convexity of $u h (X^i)^n$ and the tangent at $X=w$ give
\[
 huX^j-cX^i\ge-K,\qquad
 P(z)\ge -K-2 w^{m/2}-20c\lambda^4-20c w^{m/2}.
\]
Here $w^{m/2}=\lambda^{4m/j}\le\lambda^{11}$. Up to $z=.001$, the inequality $z^{1-s}(|\log z|+v)<.1$ gives $F(z)\ge .8h z^s$. Hence on $[w^{m/2},.001]$, $P(z)\ge .8h\lambda^4-41c>0$.

\textbf{Stationary contacts.} On the two curvature intervals of Section 4, $|L'|\le2000c$. Taylor's inequality at $x$ bounds the upward shift relative to $P(x)$ by
$\max_{d\ge0}(2000cd-.05hd^2)=2\cdot10^7c^2/h$.
At $y$ the same bound controls the downward shift. On $[.99,1]$, $P$ is increasing since $F'>.1h$ and $|L'|\le2000c$.

\newpage
\sub{Closing the dual bound}
To see that no extremum has been missed, use the monotonicity of $F$ between $0,x,y,1$. Outside the neighborhoods of $x$ and $1$, its upper margin from $A$ is at least $10^{-7}h$: at either boundary around $x$ the distance is at least $.002$ and the curvature magnitude at least $.1h$. At $.99$ integrate the slope bound. On $[.001,1]$ outside the neighborhood of $y$, its lower margin from zero is at least $10^{-7}h$ by the same argument at $.46,.50$ and the endpoint bounds. These margins exceed $82c$. Combining the estimates gives
\[
 \osc P\le P(1)+K+e_1,\qquad
 e_1=4\cdot10^7 c^2/h+3\lambda^{11}+20c\lambda^4.
\]
Substituting $c\le m^2\lambda^8$ and $H>.06h\lambda^8$ gives
\[
 e_1/H\le 10^9 m^6\lambda^8+50m\lambda^3+400m^3\lambda^4<\eta .
\]

Integrate against the original signed pair defining $D$. Its integral of $P$ is $P(1)+qK$, since $P(0)=0$. Denote this signed integration by $\langle D,P\rangle$. The oscillation exceeds this reference value by at most $MK+e_1$. The penalty in (\ref{dual}) changes by $E(\alpha-\beta+c)$. Since $D(s)=-E$ and $D(1)=E$, the high-order perturbations cancel exactly:
\begin{align*}
 2R_{B\cup\{i\}}-2R_B
 &\le \langle D,L\rangle+MK+e_1+E(\alpha-\beta+c)\\
 &=-c(D(ih)-E)+MK+e_1\\
 &=-M(cw^i-K)+e_1=-H+e_1 .
\end{align*}
This proves the opposite bound using only three powers. Monotonicity under additional observations finishes Theorem \ref{main}.\hfill$\square$

\sub{How much gain can be missing?}
In particular, the fraction of the available gain missed by the proposed triple is bounded by
\[
 0\le\frac{R_{B\cup\{i\}}-R_{[m]}}{R_B-R_{[m]}}
 \le\frac{2\eta}{1+\eta}<10^{-226}\qquad(m\ge6000).
\]
This concerns the relative shortfall in an already very small gain, not a relative accuracy claim about estimated moments. If $T_2\le0$, the original pair satisfies the second-order constraint since $D(2h)\ge E-Mh>0$. Hence $R_{B\cup\{2\}}=R_B$ in that case, while adding order one strictly improves the radius. In the thin zone where the scales nearly coincide the comparison does not assert exact optimality of either triple.

\newpage
\sect{Exact selection under a three-observation budget}
\begin{thm}[Unique design]\label{exact}
At the levels of Theorem \ref{main}, every optimal set of at most three observations is one of $\{1,j,m\}$ and $\{2,j,m\}$. If
$\min(w_1,w_2)\le(1-4\eta)w$, the larger displacement selects the unique minimizer. For every allowed $6000\le m<10^{300}$ the separation holds. Equivalently, choose order one when $Z=T_2-T_1^2<0$ and order two when $Z>0$ throughout that finite range.
\end{thm}
\sub{Why both high orders are compulsory}
The sparse gain bound alone cannot identify the optimal set. We construct a different witness for a design missing either high order. Write $\delta=h^{10}$ and now set $W=2w$. Start with the contact pair. Prescribe changes $b_a,b_{a+1},b_m$ at the three touching grid points, initially zero. If $m$ is missing set $b_m=\delta$. Otherwise $j$ is missing and we set $b_j=-\delta$. Only a constraint absent from the design is relaxed.

Move the atom as in Section 4, adding the following vector to the right side of the solve for $J\Delta$:
\[
 (b_a,b_m,(b_{a+1}-b_a)/h)^\top .
\]
Since $W\le 2\sqrt h\le h^{1/3}$ and $a>m/3$, $W^a<h^{30}$. Now $\|\Delta\|_\infty\le\gamma_0=200m\delta$. At each of the three contacts the discrepancy from the prescribed value is at most $e=10^5\gamma_0^2$ by the same unscaled Taylor bound. At other points the change beyond $-MW^k$ is at most $51\gamma_0<.01h^2$. For orders one and two the displacement gives upper slack at least $.07w^k$ before this perturbation. The other margins in Section 4 still hold: in the valley use $W^{.30m}<h^3$, outside it use $W<.026$, and on $3h\le l\le1-h$ use the upper margin $.1h$. Mix with a common atom as before using $E/(E+e)$.

In particular the bound $e$ controls the errors relative to the prescribed moments even at the relaxed order. For every observed contact the prescribed value has modulus $E$. For the relaxed contact the target decomposition is evaluated before mixing, and the mixing step can decrease the entire target difference by at most $e/E$ since it lies in $[-1,1]$.

The target difference is the residual pairing minus $huD(s)$ plus $(1+hv)D(1)$, with moments of the chosen witness substituted. The prescribed change increases the latter two terms together by at least $.91h\delta$. The cost is bounded by $500h\gamma_0^2+hW^j+2e+e/E$. Hence every such design $J'$ satisfies
\[
 2R_{J'}-2R_B\ \ge\ .91h\delta-10^7\gamma_0^2-h^{31}
 >.8h\delta.
\]
Indeed $10^7\gamma_0^2/(h\delta)=4\cdot10^{11}h^7<.01$. If both high orders are present but neither low order is included, the unmodified pair is feasible: all grid constraints from order three onwards hold by Section 4. Theorem \ref{main} gives a strict gain for a low extension. This proves the two-design reduction.

\newpage
\sub{Strict comparison of the two remaining designs}
Suppose the smaller scale is at most $(1-4\eta)w$ and let $k$ be its index. Use the unmodified linear solve of Section 4 with $W=(1-3\eta)w$. Only the low-order constraint at $k$ is needed. Since $T_k\le((1-4\eta)w)^k$, we have $W^k-T_k\ge\eta w^k$ for $k=1,2$. Thus the upper slack exceeds $51\gamma$ by Section 4. The lower constraint also holds. Restoring the high contacts and mixing as before yields
\[
 \frac{2(R_B-R_{B\cup\{k\}})}{H}
 \le (1+15\gamma)(1-3\eta)^j+10^7\gamma^2/H
 <1-2\eta .
\]
Here $15\gamma+10^7\gamma^2/H<\eta$. The larger scale achieves at least $1-\eta$ in these units. This proves strict comparison. Failure of the separation test requires $T_2>0$ and
\begin{equation}
 |Z|<8\eta w^2\le8\eta h. \label{narrow}
\end{equation}

\sub{An integer certificate covering the finite range}
We prove $|Z|>10^{-6}h^2$ on the stated finite range. This implies separation since $8\eta<10^{-6}h$. To remove cancellation define $F_i=D(ih)-E$ and write the interval Taylor expressions
\[
 F_i=h(b_t+Ld+i\ell)+h^2 A_i,\qquad
 C_t(d,h)=\frac{(F_1/h)^2/M-A_2}{L},\qquad
 d_t=-(b_t+2\ell)/L .
\]
The quantities $A_i$ include the full remainder. The exact identity
\[
 MZ=hL(d-d_t-hC_t(d,h))
\]
shows that any counterexample must have
$|(d-d_t)m-C_t|\le10^{-6}M/L<10^{-7}$. On each of the 40 cells, interval substitution gives $10.01<C_t<13.99$. Therefore $10<(d-d_t)m<14$.

On a dyadic block $[l,r']$ starting at $6000\cdot2^k$ and clipped at $10^{200}-1$, enclose $C_t$ over $d_t+[10/r',14/l]$, $0\le h\le1/l$, and enlarge by $10^{-7}$ on both sides. Write the result as $[c_-,c_+]$. The contact solution is the same in these computations: on the common box checked by \texttt{audit03.py} the preconditioned Jacobian defect is below $.8$ in row-sum norm. If a counterexample occurs in a subblock $[u,v]$, the integer $a$ lies strictly between
\[
 mr_*+d_t+c_-/v\quad\text{and}\quad mr_*+d_t+c_+/u .
\]
We test this short interval with outward-rounded affine bounds.

\newpage
\sub{Two ways to count the integers}
Let $D_0=10^{410}$ and $R=\lfloor D_0 r_*\rfloor$, as certified by the limiting-root enclosure. Replace $r_*$ in the lower and upper lines by $R/D_0$ and $(R+1)/D_0$ respectively. Round the intercepts outwards to the same denominator. Equality of the sums of the floors of the two lines excludes all offending integers, since every termwise difference is nonnegative. On inequality bisect. At a singleton with difference one, the only possible $a$ is the upper floor. Re-evaluate $C_t$ using that integer and the specific degree, with the same outward padding.

For reproducibility let $S(n,b,a,c)=\sum_{i=0}^{n-1}\lfloor(ai+c)/b\rfloor$. Extract integer quotients from $a,c$ first, adding the corresponding arithmetic progression and constant. For reduced $0<a<b$, $0\le c<b$, put $k=\lfloor(an+c)/b\rfloor$. Counting horizontal levels gives
\[
 S(n,b,a,c)=S(k,a,b,(an+c)\bmod b).
\]
For example, summing $n-\lceil(bj-c)/a\rceil$ for $1\le j\le k$ and reversing the order gives this formula. If $a=0$ the reduced sum is zero. A second implementation uses $k'=\lfloor(a(n-1)+c)/b\rfloor$ and subtracts the ceiling sum for $1\le j\le k'$ from $nk'$. Both recursions reduce the denominator after extraction.

\begin{center}
\begin{tabular}{lrrr}
\toprule Branch & Certified blocks & Refined singletons & Unresolved blocks\\\midrule
Q & 6,266 & 0 & 0\\
P & 6,124 & 1 & 0\\\bottomrule
\end{tabular}
\end{center}
For $10^{200}\le m<10^{300}$ use blocks beginning at $10^{200}2^k$ clipped at $10^{300}-1$, with one envelope per side over $d_t+[0,14/10^{200}]$, $0\le h\le10^{-200}$, the same padding and denominator $10^{620}$. Here the limiting root is enclosed at radius $2^{-2300}$ inside the original box. This adds 2,137 Q and 2,053 P blocks to the initial 4,129 and 4,071 respectively, included in the totals above.

The one refinement is $m=46512$ on P. A separate fixed-degree solve gives $a=15653$ and $-4.899\cdot10^{-11}<Z<-4.898\cdot10^{-11}$. Both displacements are positive, but order one wins. The unique design is $\{1,15654,46512\}$. The audit checks the endpoints and the absence of gaps, recomputes the enclosures and both integer sums, and verifies the refinement. The programs share the analytic inputs. This completes the computer-assisted part of Theorem \ref{exact}.\hfill$\square$

\sub{Scope of the uniqueness statement}
The certificate applies to the two closed bands in Section 2 and their corresponding noise levels. A degree outside the bands receives no classification. Within the covered range the selected triple is unique among all subsets of size at most three. This does not imply uniqueness of an optimal estimator on that triple. The precision required to compare gains explains why decimal comparisons of separately computed radii can obscure this strict ordering.

\newpage
\sect{A stability interval and exactly one local switch}
Keep an eligible $6000\le m<10^{300}$ fixed. All unsubscripted contact data in this section are at the original level $E=2\varepsilon$. Write
\[
 \nu=2t-1,\quad E_z=E+\nu z,\quad
 b_{\rm win}=\min(10^{-6}h^2,|Z|/1000),\qquad
 S=\sqrt{H/h}=\sqrt{Mu w^j}.
\]
Here $z$ is a signed change of the doubled noise bound, not the integration variable, which we now denote by $v_0$. Put $s_o=r+(1-t)h$ and $J_c=\{a,a+1,m\}$. Let $J_i=B\cup\{i\}$ with $i$ selected by Theorem \ref{exact}.
\begin{thm}[One local switch]\label{stable}
There is exactly one switch on $[-b_{\rm win},b_{\rm win}]$. Its position $z_*$ satisfies
\[
 10^{-3}S<z_*<10^5 S .
\]
For $z<z_*$ the unique minimizer is $J_i$, and for $z>z_*$ it is $J_c$. At equality precisely these two sets minimize. The noise level is $E_z/2$. In particular the outward half has guaranteed width $b_{\rm win}/2\ge 5\cdot10^{-10}h^2$ in the original error variable.
\end{thm}
\sub{Moving the supporting measures}
Hold $x,y,u,v$ fixed. Use the contact pair with weights
\[
 (p_z,q_z)^\top=(p,q)^\top+\nu z(P,Q)^\top,\qquad
  (P,Q)^\top=C_-^{-1}(-1,1)^\top,\quad C_-=C^\top\operatorname{diag}(1,-1).
\]
Then $D_z(s)=-E_z$, $D_z(1)=E_z$. The same residual $F$ certifies
$2R_B(E_z/2)=A+(hu+1+hv)E_z$. For any design $J'$ its doubled gain
\[
 g_{J'}(z)=2R_B(E_z/2)-2R_{J'}(E_z/2)
\]
is convex and continuous: the dual formula is an infimum of affine functions for the radius, and the baseline is affine here. The neighboring constraint has signed slack
\[
 D_z(s_o)+E_z=-\kappa h z,\qquad
 \kappa=\frac{P(x^{r+h}-x^r)-Q(y^{r+h}-y^r)}h\in(5.46,5.464).
\]
Indeed the two weight columns at powers $s,1$ are $(x^s-1,x-1)^\top$ and $(-y^s,-y)^\top$. Subtracting the active equation at $s$ from the neighboring one gives the increment $\nu z(-\nu h)\kappa$. Thus the same inward coordinate works on Q and P, although increasing $z$ decreases the noise on Q.

Thus the neighbor is feasible outwards and violated inwards. The sharper enclosure is verified in Section 7. The exponent derivative on $[r,r+h]$ already gives $5<\kappa<6$. The 40 cells in \texttt{stability.py} give $|P|,|Q|<4$, $\|J^{-1}\|_\infty<8$, $14.5h<T_1<16h$, $|T_2|<.4h$. These also explain why changing the sign of the noise perturbation exchanges the two roles on P and Q.

\newpage
\sub{Low-order separation throughout the interval}
Define $M_z,T_{k,z},w_z,Z_z,H_z$ from the moved pair as before, with $E_z$ in place of $E$. We have $.069<M_z<.081$. The derivative in $E_z$ of $D_z(kh)-E_z$ is $P(x^{kh}-1)-Qy^{kh}-1$, of magnitude below 6 for $k=1,2$. Hence
\[
 |T_{k,z}-T_k|\le100|z|,\qquad |Z_z-Z|\le 110|z|,
 \quad |Z_z|>.8\cdot10^{-6}h^2 .
\]
Indeed the numerator for the difference of normalized values is bounded by $(6+4|T_k|)|z|$ before division by $M_z$. In particular $14h<w_z\le\sqrt h$. The winning index is unchanged and the other scale is below $(1- 3\cdot10^{-7}h)w_z$, by factoring the difference of squares when $T_{2,z}>0$.

For either low extension, a witness need only respect $s,1$ and its own low order. For a trial atom $W^m$ with $W\le(1+h)w_z$, restore the equalities at $s,1$ by changing $p_z,q_z$ only. The matrix is $C_-$ with $(W^j,W^m)^\top$ added to its second column and the right side is $M_z(W^j,W^m)^\top$. Its inverse norm is below 10 by the geometric series bound, so each correction is below $2W^j$. Only the moved atom costs residual. Thus whenever $W^k-T_{k,z}\ge 100 W^j$,
\[
  g_{J_k}(z)\le (M_z+2W^j)huW^j .
\]
The low upper inequality follows by subtracting $M_z W^k$ with correction at most $6W^j$, and the moment remains positive since $W<.026$. For the losing index take $W=(1-10^{-7}h)w_z$. Its slack is at least $10^{-7}h w_z^k$ and $(1-10^{-7}h)^j\le (1+10^{-7}/3)^{-1}$. For the winner take $W=(1+h)w_z$, using $(1+h)^j<1.5$.

The three-power dual construction in Section 4 uses only $D_z(s),D_z(1)$ and the selected low excess. Thus it still applies: $M_z u>.06$, the residual and matrix $C$ are unchanged and all bounds on $\lambda$ hold with $w_z$. Consequently
\[
 g_{\rm loser}(z)<(1-2\cdot10^{-8})H_z,\qquad
 (1-\eta)H_z\le g_{J_i}(z)<2H_z .
\]
For $|z|\le h^5$ we also have $.99H<H_z<1.01H$. In fact $|w_z^2-w^2|\le100|z|$ and $w^2>196h^2$, so $j|\log(w_z/w)|<h^2$; the mass factor changes by at most $4|z|/M$. These estimates control the competing gain without numerical subtraction.

\newpage
\sub{A second certificate for compulsory orders}
We now use exact local correction in place of the final mixing step of Section 5. Work first at the original pair. After moving the zero atom to $W^m$, restore the desired three moments by varying $(p,q,x)$ with $y$ fixed. Use the coordinates at $r,1$ and the divided difference across $r,r+h$. The unshifted Jacobian is $J$.

For a missing high order prescribe changes from the original moments of $-\nu z$ at both adjacent powers and $\nu z$ at 1. Additionally relax a missing constraint as in Section 5, by $\delta=10^{-6}h^3$ upward at order $m$ if absent, or downward at $j$ otherwise. Take $W=2w$. The initial discrepancy in maximum norm is bounded by
\[
 |z|+m\delta+2m W^a<2.1\cdot10^{-6}h^2.
\]
On the cube of radius $\rho=4\cdot10^{-5}h^2$ the Jacobian change has norm at most $10^5\rho+2mW^a$. To see this, differentiate the rows $b(l)$ of Section 4 in the variables $p,q,x$; for the divided row differentiate also in $l$. On $x\ge.025$, $|\log x|<4$, $0<l\le1$, the second partials and their exponent derivatives are bounded by $10^4$ (use $|l(l-1)|\le1/4$). Summing over three coordinates twice suffices. The last term covers the weight of the moved atom. Preconditioning by $J^{-1}$ gives a contraction factor below $.1$ and initial step below $.5\rho$, proving exact restoration.

All other constraints follow from Section 4 with upper or lower margins reduced by at most $51\rho+|z|<.01h^2$ beyond the displacement. At the first two orders the displacement slack is at least $.07w^k$. The cost relative to the affine baseline is at most $500h\rho^2+h^{31}$ in the residual, while relaxing the missing order adds at least $.91h\delta$ to the target difference. Hence the design is strictly worse than $B$.

With both required orders present and no low order or neighbor, the moved pair with weights $p_z,q_z$ and atom still at zero is feasible. The other grid margins absorb $9|z|$. Only $J_i$ and $J_c$ can therefore win. For $z\le0$ the same pair certifies $g_{J_c}(z)=0$.

More explicitly, the residual and the active coefficients still give the same affine baseline after changing $E$ to $E_z$. At the missing order the product of its coefficient and the prescribed relaxation is positive, at least $.91h\delta$. The cost divided by $h\delta$ is bounded by $500(4\cdot10^{-5})^2h/10^{-6}+10^6h^{27}<.01$. For designs containing the two baseline orders only one extra slot remains, so the preceding exclusions exhaust all alternatives.

For $z>0$ use the exact restoration again with $W=0$, no relaxed order and radius $20z$. The initial discrepancy is $z$ in the divided coordinates. The same contraction estimate gives a witness for $J_c$. The residual changes only at $x$, with cost at most $500h(20z)^2$, giving
\[
 0\le g_{J_c}(z)\le 2\cdot10^5h z^2 .
\]

\newpage
\sub{A dual direction for the neighboring power}
For $z>0$ put $d(v_0)=v_0^{s_o}-v_0^s$ and define
\[
 L_c(v_0)=d(v_0)+\alpha v_0^s+\beta v_0,\qquad
 C(\alpha,\beta)^\top=-(d(x),d(y))^\top .
\]
Then $L_c(x)=L_c(1)$ and $L_c(y)=L_c(0)=0$. Since $\sup |d|\le h/(.336\,\mathrm e)$, the sharper pointwise bounds $|d(x)|,|d(y)|\le 1.2h$ give $|\alpha|,|\beta|\le12h$. Thus $|L_c|\le26h$. On the three contact neighborhoods of Section 4, $|L_c'|<600h$ by differentiating in the exponent and using $v_0\ge .025$.

Use residual $F+\theta L_c$ with $\theta=10^{-8}z$. The original coefficient signs persist and the adjacent coefficient is $-\theta$. There is no new negative minimum at zero: on $[0,.001]$, $F\ge.8h v_0^s$ and $L_c\ge-(1+24h)v_0^s$. Elsewhere the margins of Section 4 apply since $52\theta<10^{-7}$. The derivative remains positive near 1, and at each stationary contact the shift costs at most $(600h\theta)^2/(.2h)$. The total oscillation increase is at most $\theta L_c(1)+10^7h\theta^2$.

The signed pair evaluates $L_c$ to $L_c(1)$. Adding the penalty change cancels the two old coefficients:
\[
 L_c(1)+E_z(\alpha-\beta)=D_z(s_o)-D_z(s)=-\kappa h z .
\]
This is the dual-cone step: a nonnegative amount of the neighboring constraint repairs the loss of feasibility. We conclude that
\[
 g_{J_c}(z)\ge\kappa h z\theta-10^7 h\theta^2\ge7\cdot10^{-9}h z^2 .
\]

\sub{Why a second crossing is impossible}
We have $S\le h^{m/12}$ and $10^7S<h^5<b_{\rm win}$. Up to $10^{-3}S$ the central gain is at most $.2H$, below the winning low gain. From $10^5S$ to $h^5$ the central gain is at least $70H$, above the low gain. For $h^5\le z\le b_{\rm win}$ use $2H_z\le2h^{1+m/6}<7\cdot10^{-9}h^{11}$. Continuity gives a crossing $z_*$ between the stated bounds. At any such crossing the central gain exceeds $.9H$. By convexity every subsequent central secant starting there has slope at least $.9H/(10^5 S)$, while every low secant from that point up to $10^5 S$ has slope at most $3H/((10^7-10^5)S)$ by comparison to $10^7S$. The latter is strictly smaller. This proves Theorem \ref{stable}.\hfill$\square$

\newpage
\sect{The leading constant for the switch}
\sub{A common curvature on the two sides}
We sharpen Theorem \ref{stable} at the contact levels of Section 2. Let $D$ act on functions by signed integration against the original pair. Set
\[
 d_0(v_0)=\frac{v_0^{s_o}-v_0^s}{h},\qquad
 L(v_0)=d_0(v_0)+\alpha_0 v_0^s+\beta_0 v_0,\quad
 C\binom{\alpha_0}{\beta_0}=-\binom{d_0(x)}{d_0(y)}.
\]
Thus $L=L_c/h$ in the notation of Section 6. Define
\[
 X=-f''(x),\quad Y=f''(y),\qquad
 K=\frac{pL'(x)^2}{X}+\frac{qL'(y)^2}{Y},\qquad
 c_*=\frac{\kappa^2}{2K},\quad B_*=\frac{1}{2\sqrt{c_*}} .
\]
\begin{thm}[Switch coefficient]\label{sharp}
For every eligible $6000\le m<10^{300}$ let $\Delta\varepsilon=z_*/2$ be the absolute switching distance in the original error variable. Then
\[
 \left|\frac{\Delta\varepsilon}{B_* S}-1\right|\le 5\eta,\qquad
 \boxed{.06433\,S<\Delta\varepsilon<.06446\,S}.
\]
Here $S=\sqrt{2mG}$, $\eta=m^{-m/100}$. The level of the switch is $\varepsilon+\nu\Delta\varepsilon$. The coefficient $B_*$ varies with the degree.
\end{thm}
\textbf{Interpretation.} In the dual direction the loss from moving the two stationary contacts has quadratic cost $K/2$ per squared unit of normalized multiplier. On the measure side the weighted cost of moving the atoms is minimized subject to one first-order correction. Both give the same coefficient. We justify exact optimality of the local solution before estimating the remainder.

\sub{Seven equations near the baseline}
Retain the inward parameter $z>0$. Perturb the normalized residual to
\[
 f_z(v_0)=f(v_0)+A_1 v_0^s+A_2 v_0+\theta d_0(v_0).
\]
Order the unknowns as $\xi=(x',y',A_1,A_2,\theta,p',q')$, starting at $\xi_0=(x,y,0,0,0,p,q)$. Let $D'$ be the signed pair with these new atoms and weights. Impose
\begin{align*}
 f_z(x')-f_z(1)=f_z(y')=f_z'(x')=f_z'(y')&=0,\\
 D'(s)=-E_z,\quad D'(1)=E_z,\quad D'[d_0]&=0 .
\end{align*}
Here $D'(s)$ is shorthand for a power moment and brackets denote integration of a function. The last condition forces both adjacent moments to be $-E_z$.

\newpage
\sub{Tangent and common coefficient}
Use dots for derivatives at zero. The two value equations imply
$(\dot A_1,\dot A_2)=\dot\theta(\alpha_0,\beta_0)$.
Differentiating stationarity gives
\[
 \dot x=\dot\theta L'(x)/X,\qquad
 \dot y=-\dot\theta L'(y)/Y .
\]
To see the contribution of the weights, subtract the moving pair in Section 6 from the new pair. Both match at $s,1$, so their difference integrates $L$ and $d_0$ identically. The new integral of $d_0$ vanishes, whereas the moving pair gives $-\kappa z$. Since $L(x)=L(1)$ and $L(y)=L(0)=0$, the weight derivatives disappear. Hence
\[
 pL'(x)\dot x-qL'(y)\dot y=\kappa,\qquad
 \dot\theta=\kappa/K,\qquad
 \tfrac12(pX\dot x^2+qY\dot y^2)=c_* .
\]
The minimum of $(pX a_1^2+qY a_2^2)/2$ under
$pL'(x)a_1-qL'(y)a_2=\kappa$ equals
$\max_{\tau\ge0}(\kappa\tau-K\tau^2/2)$. The displayed tangent attains both bounds. Positivity of $\dot\theta$ is essential for the coefficient sign.

\sub{Uniform local existence and equality of the certificates}
Let $\Psi(\xi,z)$ be the seven residuals just displayed, right sides subtracted, and $J_*=\Psi_\xi(\xi_0,0)$. The checks below give
$\|J_*^{-1}\|_\infty<90$, $21<\dot\theta<23$ and $60<c_*<61$.
On the cube of radius $10^{-4}$ about $\xi_0$ the Jacobian is Lipschitz with constant $10^{12}$ in maximum norm. For details, the arguments at the interior contacts exceed $.025$ with $|\log v_0|<4$. Derivatives through order three of $d_0$ are bounded by $10^8$ using the exponent derivative of $(l)_{\underline{k}}v_0^{l-k}$ for $0\le k\le3$, $.336<l<.338$, with $(l)_{\underline{k}}$ the falling factorial. The analogous bounds hold for $f$ by differentiating $f''$ and using the logarithmic bound for its first difference. Each second partial of $\Psi$ is then below $10^{10}$; summing over two indices costs at most 49.

For $0<z\le10^5 S$ we have $z<h^{490}$. On the cube of radius $200z$, the Newton map preconditioned by $J_*^{-1}$ has initial displacement at most $90z$ and derivative norm at most $90\cdot10^{12}\cdot200z<.1$. It has a unique fixed point there. Taylor's formula, with $z$ entering affinely and independently of the unknowns, gives
\[
 \|\xi-\xi_0-z\dot\xi\|_\infty
 \le 90\cdot10^{12}(200z)^2/2<10^{20}z^2 .
\]

\newpage
\sub{Exact central gain and a remainder bound}
In particular $0<\theta<h(u+A_1)$ and $1+h(v-A_2)>0$. In the residual $h f_z$ the two fractional powers have positive coefficients, and the fitted coefficient of the first power is positive. The second derivative of $f_z$ changes sign at most once: after division by $v_0^{h-1}$ it is a positive constant minus a sum of positive multiples of strictly decreasing powers. The stationary contacts are therefore the only two interior extrema, with the order and values required by the dual certificate. The new pair has positive weights and saturates all three constraints with matching signs. By (\ref{dual}) it and the residual attain the same optimum.

In detail, the fitted coefficients at $(s,s_o,1)$ are
\[
 \big(-h(u+A_1)+\theta,\ -\theta,\ 1+h(v-A_2)\big).
\]
They have signs $(-,-,+)$ because $\theta/z$ differs from $\dot\theta$ by at most $10^{20}z$ and $200z\ll h$. Their moment differences are $(-E_z,-E_z,E_z)$. These identities give the termwise equality conditions of Section 3. The endpoint values are $f_z(0)=0$ and $f_z(1)=u-v+A_1+A_2>0$.

Using the \emph{original} residual $F$ on this pair cancels both moving baseline terms. Consequently
\[
 \frac{g_{J_c}(z)}h
 =p'[f(x)-f(x')]+q'[f(y')-f(y)] .
\]
Taylor expansion around the two stationary points gives
\[
 \left|g_{J_c}(z)/h-c_*z^2\right|\le10^{30}z^3 .
\]
Indeed the weights and coordinates move by at most $200z$. Each cubic remainder is bounded by $10^8(200z)^3/6$. In the quadratic terms the error in each squared displacement is at most $400z\cdot10^{20}z^2$, and both curvatures are below 1000. These bounds, including the changes of weights, suffice.

\sub{Matching the low-order gain}
A constant-factor estimate on the low gain would obscure the coefficient. Use instead the weight-only witness of Section 6 with $\lambda_z=w_z^{j/8}$ and $W=(1+\lambda_z)w_z$. Then
\[
 W^i-T_{i,z}\ge\lambda_z w_z^i\ge100W^j,\qquad
 W^j\le(1+2m\lambda_z)w_z^j .
\]
These follow from $w_z\ge h$, $\lambda_z\le m^{-m/48}$ and $i\le2$. Using the dual lower bound from Section 6 yields
\[
 (1-\eta)H_z\le g_{J_i}(z)\le(1+\eta)H_z ,
\]
since $(1+2W^j/M_z)(1+2m\lambda_z)\le1+\eta$. Furthermore,
$|\log(H_z/H)|\le 100m^3 z$ by the bounds on $M_z$ and $w_z^2$. For $z\le10^5S$, both $100m^3z$ and $10^{30}z$ are below $\eta/10$ by $S\le m^{-m/12}$. Hence $|g_{J_i}/H-1|\le2\eta$ and $|g_{J_c}/(hc_*z^2)-1|\le\eta$.

At the crossing the two gains coincide. Thus $c_*z_*^2/S^2$ lies between $(1-2\eta)/(1+\eta)$ and $(1+2\eta)/(1-\eta)$. Taking square roots and dividing the doubled level displacement by two proves the relative estimate in Theorem \ref{sharp}.

\newpage
\sub{Coefficient enclosures and numerical checks}
For each of the 40 original cells subdivide $0\le h\le1/6000$ into 128 equal pieces. The original cubic remainder boxes stay valid on each smaller interval. For $l=\log v_0$ and $r=s-th$, evaluate
\[
 d_0(v_0)=-\nu v_0^r L_h,\qquad
 d_0'(v_0)=-\nu v_0^{r-1}(r L_h+e^{hl}),\qquad
 L_h=l+hl^2/2+h^2l^3 e^{\xi}/6
\]
with $\xi$ between $hl$ and zero. This representation also covers $h=0$. The code \texttt{curvature.py} evaluates both the weighted curvature formula and the full tangent system by ball arithmetic. In particular, the derivative of a negative mass uses the column $(-y^s,-y)^\top$. Across 5,120 boxes it verifies
\begin{align*}
 5.46<\kappa<5.464,\quad .246<K<.249,\quad 60<c_*<61,\\
 .064331<B_*<.064459,\quad \|J_*^{-1}\|_\infty<90,\quad 21<\dot\theta<23.
\end{align*}
Combined with the relative estimate, this completes the uniform bound in Theorem \ref{sharp}.\hfill$\square$

\begin{center}
\begin{tabular}{crrrr}
\toprule
Side & $m$ & $c_*$ & $B_*$ & $\log_{10}\Delta\varepsilon$\\
\midrule
Q&6002 &60.392667&.06433953&$-2607.124921$\\
Q&6109 &60.388542&.06434173&$-2684.122566$\\
P&6067 &60.364680&.06435445&$-2348.001641$\\
P&6070 &60.363606&.06435502&$-2663.987201$\\
P&46512&60.216262&.06443371&$-27286.414666$\\
\bottomrule
\end{tabular}
\end{center}

For the five rows, \texttt{audit23.py} solves the two dual systems of Section 8 by determinants, using the same contact enclosures. It also checks all 70,735 constraints with $3\le k<m$ and $k\notin\{a,a+1\}$ for the displaced pair of Section 4, allowing the full correction $51\gamma$. The smallest certified slack exceeds $7.04\cdot10^{-10}$. The near-contact inequalities at orders one and two use the factored bound of Section 4.

The table reports rounded offsets from the exact contact level. For each row \texttt{switch.py} encloses the original equations and checks agreement of the two coefficient expressions to within $10^{-90}$. It includes the analytic remainder by widening the natural logarithm by $10\eta$ before base conversion. The CSV reports separate numerical enclosures; the analytic error bound is not a claim about the precision of the printed digits.

As a check at a resolvable displacement, the script also solves the nonlinear seven-equation system at $z=10^{-25}$ by automatic differentiation and a separate interval contraction. It verifies the coefficient signs and checks that the primal and dual enclosures overlap. Equality follows from the contact and saturation conditions. Overlap alone is a consistency check. At all five points the resulting $g_{J_c}(z)/(hz^2)$ differs from $c_*$ by less than $10^{-18}$. This test displacement is much larger than the crossing distances. The switch estimate relies on the uniform proof, not extrapolation from these tests.

\newpage
\sect{A common limit without an upper degree cutoff}
The finite separation test identifies the individual low order. A different question is when the central triple beats \emph{both} low orders. This distinction lets us pass to a genuine limit. Throughout this section $m\ge6000$ belongs to either specified band, with no upper cutoff.

\begin{thm}[Central transition and limit]\label{limit}
In the interval $|z|\le10^{-6}h^2$, there is a unique transition from the best of the two low extensions to $J_c$. Before it only low extensions can minimize; afterwards $J_c$ alone minimizes. At the transition $J_c$ ties with at least one low extension. The estimates of Theorem \ref{sharp} hold for its distance $\Delta\varepsilon$ even without the finite arithmetic certificate. With $R=\Delta\varepsilon/S$,
\[
 \lim_{\substack{m\to\infty\\m\ {\rm eligible}}} R
 =B_\infty=0.064445531873269917993266753237452\ldots
\]
where the displayed decimal is rounded. The convergence is from below on both bands.
\end{thm}

\sub{Comparison with the best low extension}
Set $g_L=\max(g_{J_1},g_{J_2})$. This function is convex as the maximum of two convex functions. Retain $w_z=\max(T_{1,z},\sqrt{\max(0,T_{2,z})})$ with its index now allowed to change at every $z$. The proof of Section 6 excluding designs missing a high order uses only $|z|\le10^{-6}h^2$, as does the feasibility argument for designs with neither neighbor nor low order. In particular neither argument requires a lower bound on $|Z|$.

For either $k=1,2$ we still have $T_{k,z}\le w_z^k$. Thus the witness with $W=(1+\lambda_z)w_z$ in Section 7 bounds \emph{both} low gains from above. Apply the dual lower bound only to an index attaining $w_z$. This gives
\[
 (1-\eta)H_z\le g_L(z)\le(1+\eta)H_z .
\]
The inequality $|w_z^2-w^2|\le100|z|$ still holds: apply the Lipschitz bound for a maximum to $T_{1,z}^2$ and $T_{2,z}$. The estimates for $g_{J_c}$ never use the low index. In particular $g_{J_c}=0$ on the outward half and the quadratic bounds hold on the inward half.

We can therefore repeat the secant argument of Section 6 with $g_L$ in place of $g_{J_i}$. The bound at $10^7S$ still holds, and this point lies in the enlarged interval. There is a single crossing with $g_{J_c}$, in $(10^{-3}S,10^5S)$. The local estimates of Section 7 then give the same relative remainder $5\eta$. This argument allows earlier changes between low extensions. At a crossing the secant bound for $g_L$ uses only convexity, even when the two low gains coincide. In the smaller window of Theorem \ref{stable} their identity is settled by the separation estimate.

\newpage
\sub{A second derivation using the dual value alone}
We derive the coefficient without differentiating the weights of the measures. Put
\[
 U(v_0)=\frac{v_0^{r+h}-v_0^r}{h},\qquad d_0=-\nu U .
\]
At fixed normalized neighboring multiplier $\tau\ge0$, take the residual
$f+A(\tau)v_0^s+B(\tau)v_0-\nu\tau U$. Here $A,B$ are local correction functions vanishing at zero. Match the two extreme values in each pair and require stationarity at the moving interior contacts. The four equations have invertible linearization, with diagonal blocks $C$ and $\operatorname{diag}(-X,Y)$ after ordering by values and derivatives. For each fixed degree the resulting analytic branch has the required signs for sufficiently small positive $\tau$.

In units of $h$, the change in the dual objective relative to the baseline is
\[
 V(\tau,z)=(1+E_z)A(\tau)+(1-E_z)B(\tau).
\]
Indeed $U$ vanishes at both endpoints, and the two fractional coefficients keep their combined absolute value under a transfer from the old to the new power. The four-contact branch gives the minimum at fixed $\tau$: solve for weights matching $s,1$ at its two interior points. They stay positive by continuity. Their signed pairing supplies a supporting linear functional for the oscillation whose derivatives cancel the two free penalty derivatives. Convexity proves the claim.

Solve $C(a_1,b_1)^\top=-(U(x),U(y))^\top$ and write
$L_+=U+a_1 v_0^s+b_1 v_0$. Then $(A',B')(0)=-\nu(a_1,b_1)$. The second value derivatives follow by eliminating the velocities in the stationary equations:
\[
 C\binom{a_2}{b_2}=
 \binom{L_+'(x)^2/f''(x)}{L_+'(y)^2/f''(y)},\qquad
 (a_2,b_2)=(A'',B'')(0).
\]
In particular $V_\tau(0,0)=0$ by the adjacent contact. The mixed derivative is $-(a_1-b_1)$ and $V_{\tau\tau}(0,0)=(1+E)a_2+(1-E)b_2$. Thus the dual value yields the formula
\[
 \boxed{B_*=\frac{\sqrt{((1+E)a_2+(1-E)b_2)/2}}{a_1-b_1}} .
\]
The factor $1/2$ in the switch distance is fixed by the noise convention. Equating the leading gains gives $hc_*z^2=H$, hence $z=S/\sqrt{c_*}$. The absolute change of the original radius of the noise box is $z/2$. The orientation $\nu$ enters the signed change only.

For an algebraic check, multiply the first solve by the signed weight derivatives $(P,-Q)$ acting on its two rows, and the second by $(p,-q)$. This gives $a_1-b_1=\kappa$ and $(1+E)a_2+(1-E)b_2=K$. Minimizing the quadratic part of $V$ over $\tau\ge0$ gives the same second-order gain as Section 7. The finite remainder bound continues to use that section.

\newpage
\sub{Degree dependence and the approach to the limit}
At $h=0$ the function $U$ becomes $v_0^{r_*}\log v_0$ and $s=r_*$. The contact root, matrix $C$, and both oriented solves above are independent of $t$ and $d$. Their common value defines $B_\infty$. All denominators are separated from zero. Compactness of the parameter bands and the analytic contact equations give uniform convergence. The two bands recur by Section 3. The enclosure for $B_\infty$ has radius below $10^{-33}$ about the printed decimal.

More precisely, put $D_t(d)=d_{t,0}+d_{t,1}d$ and $F_t(d)=f_{t,0}+f_{t,1}d+f_{t,2}d^2$. They are the first and second Taylor coefficients of $B_*$ at fixed $d,t$. The following bound holds for the actual transition:
\[
 \boxed{\left| R-B_\infty-\frac{D_t(d)}m-\frac{F_t(d)}{m^2}\right|
          \le \frac{1051}{m^3}.}
\]
\begin{center}
\begin{tabular}{lrr}
\toprule Coefficient & Q & P\\\midrule
$d_{t,0}$&$-0.202721528047$&$-0.076245726397$\\
$d_{t,1}$&$-0.337021480180$&$-0.337021480180$\\
$f_{t,0}$&$0.286670662616$&$-0.048631688674$\\
$f_{t,1}$&$0.828787794060$&$0.560887429174$\\
$f_{t,2}$&$0.752179404818$&$0.752179404818$\\\bottomrule
\end{tabular}
\end{center}
The bound uses the exact coefficients, not the rounded table. To reproduce them, insert $r=r_*+dh$ and $s=r_*+(d+t)h$ into the seven contact equations. The order-one predictor is affine in $d$, and solving the next coefficient with the same limiting Jacobian gives a polynomial of degree at most two. These degree bounds persist through both nonsingular solves. Interpolating the formal jets at $d=-1,0,1$ therefore suffices; no eligibility assumption is made at the interpolation nodes.

\textbf{Remainder verification.} Split each band into 200 intervals of width $.0001$. On each take the contact predictor plus its interval cubic remainder from Section 4. For any endpoint of evaluation $h$, freeze the vector multiplying $h^3$ at a value giving the exact solution there. The resulting polynomial path need not solve the contact equations at intermediate points. It has the exact first two jets at zero and the exact value at $h$. Thus bounding its composed third derivative on the full segment suffices. The program \texttt{limit06.py} evaluates normalized derivatives through order three, using the integral extension of the exponential quotient and the equivalent weighted formula for $K$. It certifies $|B^{(3)}_{\rm path}|/6<1050$ and $2<F_t<3$. The relative correction $5\eta B_*$ is below $h^3$. Since $-.643<D_0<-.633$ and $-.557<D_1<-.547$, the net correction is negative for every eligible degree. This proves Theorem \ref{limit}.\hfill$\square$

\newpage
\sect{Where the two displacement scales meet}
The scalar comparison $Z=T_2-T_1^2$ distinguishes the two choices in Theorem \ref{main}. We now let $r$ vary continuously, keeping $s=r+th$ in the contact equations. The equation $Z=0$ defines $r_t(h)$ near the limiting root, since $Z_r(0,r_*)=L/M_*>0$. For clarity, the eighth equation used for continuation is
\[
 D(2h)-E-\frac{(D(h)-E)^2}{1-q}=0 .
\]
The extension at $h=0$ uses the right limit $D(0+)=1-q$. It is not the difference of total masses. At the limiting root the derivative of this equation equals that of $1-q-E$.
\[
 r_t(h)=r_*+d_t h+c_t h^2+O(h^3),\qquad d_t=-(b_t+2\ell)/L .
\]
\begin{center}
\begin{tabular}{cccc}
\toprule Branch & $d_t$ & $c_t$ & comparison at $d>d_t$ fixed\\\midrule
Q &1.28524259&12.3742221&$w_2>w_1$ eventually\\
P &1.40577468&11.2639290&$w_2>w_1$ eventually\\\bottomrule
\end{tabular}
\end{center}
For fixed $d<d_t$, $T_2<0$ eventually. More precisely, the same comparisons hold uniformly a fixed distance to either side of $d_t$. The second-order correction matters when $d-d_t=O(h)$.

\sub{Scale of the effect}
The last column gives $\log_{10}G$ rounded to three decimal places. The same rounding holds for all three gains by Theorem \ref{main}. These are evaluations of the formula with its remainder bound, not differences obtained by subtracting computed radii.
\begin{center}
\begin{tabular}{crrrccc}
\toprule Branch&$m$&$a$&$i$&$\varepsilon$&$w$&$\log_{10}G$ (approx.)\\\midrule
Q&6002&2021&2&0.03624732&0.002641&$-5215.946$\\
Q&6109&2057&1&0.03624831&0.002466&$-5369.949$\\
P&6067&2043&2&0.03624103&0.005062&$-4697.704$\\
P&6070&2044&1&0.03624131&0.002491&$-5329.676$\\\bottomrule
\end{tabular}
\end{center}
At each listed degree, \texttt{direct.py} solves the original seven equations by interval Newton verification using automatic differentiation. A preconditioned derivative bound below one on the hull of the Taylor box and the new enclosure identifies the same root. The CSV widens the natural logarithm of $G$ by $2\eta$ before conversion to base ten. The leading gain is tiny compared with the radius. Subtracting two ordinary floating-point approximations to the radii would erase it. We compute the logarithm before exponentiation.

\sub{Where uniqueness might still fail}
Call an eligible $m\ge10^{300}$ a candidate if
\begin{equation}
 |a-mr_t(1/m)|<10^6m^{-m/100}. \label{candidate}
\end{equation}
The interval calculation in Section 10 encloses the seven-equation solution with $r=a/m$ in the contraction box for the eight equations. Its only nonzero residual is $MZ$. The preconditioner has norm below $10^5$ and the contraction factor is below $.1$. Hence $|r-r_t(h)|\le10^5 M|Z|/.9$. By (\ref{narrow}), failure of separation implies (\ref{candidate}). The converse is not asserted.

\newpage
\sect{A mixed spacing bound for the two curves}
\begin{thm}[Computer-assisted spacing]\label{gap}
For $T\ge10^{300}$, at most nine candidate integers of the two types combined lie in $[T,U]$, where $U=T^{3/2}/300$. Consequently $m_{k+9}>m_k^{3/2}/300$ whenever these terms exist in the ordered union.
\end{thm}
\sub{The interval certificate}
The supplement uses Arb ball arithmetic. For the limiting root, \texttt{limit.py} preconditions the eight residuals by a midpoint Jacobian inverse. The image of a box of radius $2^{-1570}$ under the fixed-point map lies strictly inside the box with derivative norm below one. The seven-variable subsystem is checked separately. The linear coefficients of Section 3 are obtained by differentiating the residuals, with the divided difference contributing $D''(r_*)/2$ to its partial $h$ derivative. The script \texttt{edge.py} checks margins and both determinants.

For the eighth equation of Section 9, \texttt{jets.py} uses radius $10^{-170}$ and $0\le h\le10^{-200}$. The preconditioned Jacobian defect is below $0.1$ in maximum row-sum norm and the displacement below half the radius. The quotient uses $(e^v-1)/v=\int_0^1e^{sv}\,\dd s$, enclosing the normalized derivatives of order $k$ by the exponential range divided by $(k+1)!$. Recursive implicit differentiation solves with the interval Jacobian at each order. It gives $10<r_t''/2<14$.

For nodes $h_i=1/m_i$ write $g_i=a_i/m_i-r_*$ and let $V=\prod_{i<k}(h_k-h_i)$. Form columns in the order
\[
 1,\quad g,\quad g^2,\quad h,\quad hg,\quad h^2 .
\]
Define $A_t$ as the determinant of columns $(0,1,3,4,5)$ on five nodes divided by $V$, and $B_t$ as the negative of the corresponding quotient for $(0,2,3,4,5)$. Let $C_t$ be the full six-node quotient, allowing a final node $(0,0)$. The verified bounds are
\begin{align*}
 5100<A_t<5300,\quad -2000<B_t<-1400,\quad -2\cdot10^6<C_t<-10^6,\\
 -B_1/A_1\in(0.26,0.29),\qquad -B_0/A_0\in(0.35,0.38).
\end{align*}
Indeed, Newton row operations divide out $V$. Each entry of row $k$ (starting at zero) lies in the range of the $k$th derivative divided by $k!$ for the exact graph. The perturbation in any column at a nonzero node is bounded by $10^6 4^{-m_i/3}$ from (\ref{candidate}), since $m^{-1/100}\le10^{-2}$ and the column perturbation is at most twice the ordinate perturbation. Distances to other nodes are at least $1/(2m_i^2)$. The explicit divided-difference formula bounds the error by $6\cdot2^5\cdot10^6\sup_{m\ge6000}m^{10}4^{-m/3}<10^{-100}$, the padding used in the script. Translation by the enclosed limiting slope is included in the interval calculation.

\newpage
\sub{Proof of Theorem \ref{gap}}
Order each list by increasing $m_i$, so the $h_i$ decrease. For six points of the same type, take the integer rows $(m_i^2,m_i a_i,a_i^2,m_i,a_i,1)$. Their determinant has absolute value $|C_t V|\prod_i m_i^2$, nonzero by the certificate. Bounding each $|h_k-h_i|$ by $1/m_i$ for $i<k$ gives an upper bound $2\cdot10^6 U^3/T^6<1$. Hence ten points require five of each type.

On each set of five append the row $(1,X,X^2,0,0,0)$ and denote the negative determinant by $P_t(X)\in\mathbb Z[X]$. Put $L_t=\prod m_i$ and $H_t=V\prod m_i^2>0$. Translating the second coordinate and expanding along the last row yields
\[
 P_t(r_*+z)=H_t(A_tz^2+B_tz+C_t/L_t).
\]
In fact the Vandermonde product after appending zero is $-V/L_t$, accounting for the constant term. The negative root in $z$ satisfies $-2000/L_t<\delta_t<0$ by substitution, and the other root is $-B_t/A_t-\delta_t$. These positive roots are in disjoint intervals $(0.26,0.30)$ and $(0.35,0.39)$.

For five nodes, $V$ has ten negative factors. For six it has fifteen, which explains the change of sign in the constant term. The estimate $H_t<m_4m_5^2/(m_1^2m_2)$ gives
\[
 H_t^2/L_t<m_4m_5^3/(m_1^5m_2^3m_3)\le U^4/T^9 .
\]
The resultant of the original quadratics is an integer. Its absolute value is the product of the squared leading coefficients and the four cross distances between roots. Three distances are below one, and the fourth is below $2000(1/L_0+1/L_1)$. The same Vandermonde estimate gives
\[
 H_t<\frac{m_4m_5^2}{m_1^2m_2},\quad H_t^2\le U^6/T^6,\quad
 H_t^2/L_t\le U^4/T^9 .
\]
Thus $|\operatorname{Res}(P_1,P_0)|<5300^4\cdot4000\,U^{10}/T^{15}<1$.
The resultant therefore vanishes. Since the positive root intervals in the translated coordinate are disjoint, the quadratics share just the root $r_*+\delta_t$. Eliminating their leading terms yields a nonzero linear equation over the integers. Write this root as $p_0/q_0$ in lowest terms. The rational root theorem implies
\[
 q_0\le A_t H_t<5300m_4 U^2/T^3=(5300/90000)m_4 .
\]
On either side let $Y(m)=m r_t(1/m)$. Since $Y'(m)=r_*-\int_0^{1/m}u r_t''(u)\,\dd u$, its secant slope between $m_4,m_5$ lies between $r_*-14/(m_4m_5)$ and $r_*-10/(m_4m_5)$. Replacing the ordinates by integers changes this slope by at most $2m_4^{-4}/(m_5-m_4)<1/(2m_4m_5)$ by (\ref{candidate}) and $m_5\le T^{3/2}$. Also $|\delta_t|<1/(2m_4m_5)$. Therefore
\[
 0<|q_0(a_5-a_4)-p_0(m_5-m_4)|<15q_0/m_4<1 ,
\]
contradicting integrality. This proves the theorem.\hfill$\square$

\newpage
\sect{At most one exchange between the low orders}
Use the increasing noise coordinate $b=E_z-E=\nu z$ and let $I=[-10^{-6}h^2,10^{-6}h^2]$. Write $T_i(b),M(b),w(b),Z(b)$ for the moved quantities, and $g_i(b)$ for the doubled gain of $J_i=\{i,j,m\}$ in this coordinate. In particular $Z(b)=T_2(b)-T_1(b)^2$.

\begin{thm}[Order of the low designs]\label{exchange}
For every eligible $m\ge6000$, the difference $g_2-g_1$ has at most one zero on $I$. At a zero $b_e$ its sign changes from positive to negative as noise increases, with the appropriate one-sided interpretation at an endpoint. Moreover
\[
 |Z(b_e)|\le 6\eta w(b_e)^2/j .
\]
On the doubled interval $2I$ there is then a unique root $b_0$ of $Z$, and
\[
 |b_e-b_0|\le 6\eta w(b_e)^2/(59j).
\]
\end{thm}

\sub{A strip containing all possible ties}
We use $2I$ only for the two low designs and their baseline. The moved weights remain strictly feasible as probability weights, with $.069<M(b)<.081$. The formula
\[
 T_i'(b)=\frac{P(x^{ih}-1)-Qy^{ih}-1+QT_i(b)}{M(b)}
\]
gives $-75<T_i'<-60$ and $-76<Z'<-59$. Indeed the affine numerator of $T_i$ changes by at most $6|b|$ and the denominator by at most $4|b|$. Hence $14h<T_1<17h$ and $|T_2|<.5h$ by Section 6. The 40 boxes in \texttt{slope07.py} check the displayed derivative bounds using these ranges. Thus $w(b)\le\sqrt h$.

At any tie the smaller scale must exceed $(1-4\eta)w(b)$. Otherwise use $W=(1-3\eta)w(b)$ for the smaller design in the weight correction of Section 6. The slack is at least $\eta w(b)^i>100W^j$. Its gain divided by $M(b)hu w(b)^j$ is at most $(1+30W^j)(1-3\eta)^j<1-2\eta$, whereas the larger design achieves at least $1-\eta$. In particular $|Z(b_e)|<8\eta h$. This argument also identifies the winning order whenever $|Z|\ge8\eta h$, with order two winning for positive $Z$.

\newpage
\sub{Comparing true slopes without differentiating an error bound}
Fix any tie $b_e$ and put $\delta=h^5$. On $|b-b_e|\le\delta$ we have $b\in 2I$ and $|Z(b)|<8\eta h+76h^5<h^4$. Consequently
\[
 195h^2<T_2(b)<290h^2,\qquad
 H_i(b)=M(b)hu\,T_i(b)^{j/i},\qquad
 (1-\eta)H_i\le g_i\le(1+\eta)H_i .
\]
For the last inequalities use Sections 4 and 7 separately with $w_i=T_i^{1/i}$ in place of the maximum. Both scales lie in $[h,\sqrt h]$. The dual polynomial uses only the matching identity $w_i^i=T_i$ and the two high contacts. The upper witness uses $W=(1+w_i^{j/8})w_i$ and needs no other low constraint. Thus neither estimate requires a predetermined winner.

At the tie, $|\log(H_2/H_1)|\le\log((1+\eta)/(1-\eta))<3\eta$. Since $H_2/H_1=(T_2/T_1^2)^{j/2}$, the mean value theorem for the logarithm gives the claimed bound on $|Z(b_e)|$. The slope of $Z$ and the extra room in $2I$ give the root and its location.

Write $L_i=\log H_i$. Since $0<Q<4$, $m/3<j<m$ and $M'=-Q$, we obtain
\[
 L_2'\le-\frac{60m}{6\cdot290h^2}<-m^3/30,\qquad
 0>L_1'\ge-4/.069-75m/(14h)>-6m^2 .
\]
Put $A_e=g_1(b_e)=g_2(b_e)>0$. By convexity, every subgradient $s_i$ of $g_i$ at this point satisfies
\begin{align*}
 s_2/A_e &\le \frac{g_2(b_e+\delta)/A_e-1}{\delta}
 \le \frac{\exp(3\eta-m^3\delta/30)-1}{\delta}<-m^3/100,\\
 s_1/A_e &\ge \frac{1-g_1(b_e-\delta)/A_e}{\delta}
 \ge \frac{1-\exp(3\eta+6m^2\delta)}{\delta}>-14m^2 .
\end{align*}
Here $\eta\le h^{60}$, $1-e^{-x}\ge x/2$ and $e^x-1\le2x$ for $0\le x\le1$. As $m>1400$, both one-sided derivatives of $g_2-g_1$ at every zero are negative. In particular both one-sided slopes are strictly negative because $-m^3/100+14m^2<0$. The zero set is closed in the compact interval and each zero is isolated, hence there are only finitely many. Between consecutive zeros the sign would have to be both negative just after the first and positive just before the second, contrary to continuity. This argument uses one-sided signs also when a zero is an endpoint. This proves Theorem \ref{exchange}.\hfill$\square$

\textbf{Consequence.} In increasing $z$, the possible low sequence is $J_2,J_1$ on P and $J_1,J_2$ on Q, with either term possibly absent. Theorem \ref{limit} then gives at most two changes of the optimal design on $I$, including the final move to $J_c$. A coincident exchange and central crossing permits a three-way tie. The result does not decide the index at $b=0$ inside the unresolved strip.

\newpage
\sect{Resolving equality of the leading gains}
Fix $b\in I$ as in Section 11. Suppress its argument and write $p,q,M$ for the moved weights and mass. Use the first scale $v_1=T_1$ throughout, even when $T_2>v_1^2$. Define
\[
 H_1=Mhu v_1^j,\quad c_i=hu(j/i)v_1^{j-i},\quad
 D_*=\frac{c_2^2}{h},\quad \delta=\frac{c_2}{100h}.
\]
\begin{thm}[One-sided location of the exchange]\label{tie}
For every eligible degree $m\ge6000$ the following implications hold:
\[
 Z\le\delta\ \Longrightarrow\ g_1-g_2>.009D_*,
 \qquad Z\ge20000\delta\ \Longrightarrow\ g_2>g_1 .
\]
Thus order one wins at equality of the leading gains. Any actual low tie satisfies $\delta<Z<20000\delta$, with $\delta$ evaluated at that tie. In particular, for $b_e,b_0$ of Theorem \ref{exchange},
\[
 \delta(b_e)/76<b_0-b_e<20000\delta(b_e)/59 .
\]
\end{thm}
The last assertion follows from the derivative bounds in Section 11. The comparison concerns the two low designs, even if the central triple has already won.

\sub{Two dual tests at the same displacement}
Use the polynomial of Section 4 for each $i$ with $w$ there replaced by $v_1$ and $K=c_i(1-i/j)v_1^i$. We claim
\[
 g_i\ge H_1+Mc_i(T_i-v_1^i)-11c_i^2/h .
\]
Indeed the cancellation at the two high contacts is unchanged. The following bounds hold for both tests, as checked in \texttt{tie08.py} using $0\le ih\le2/6000$ and $0\le K/c_i\le17h$:
\[
 0<\alpha/c_i<3,\quad |\beta/c_i|<3,\qquad
 \begin{array}{ll}
 |L'|<12c_i,\ -100<f''<-10 & [.025,.031],\\
 |L'|<2c_i,\quad 1<f''<3 & [.46,.50].
 \end{array}
\]
The two stationary shifts therefore cost at most $(12^2/20+2^2/2)c_i^2/h$. On $X=z^h\le2v_1$, positivity of $\alpha$ and the tangent inequality give $P(z)\ge-K-2(2v_1)^m$. Here $2v_1\le v_1^{4/5}$, $2j<.676m$ and $c_1>.3v_1^j$, so this extra cost is below $c_i^2/h$. For $X\ge2v_1$ up to $z=.001$, $.8hX^j>7c_i$ by $j>m/3$ and $v_1>14h$. The remaining margins are those of Section 4. Integrating as there proves the claim.

\newpage
\sub{A feasible perturbation that separates the gains}
Assume $Z\le\delta$. Move the positive interior contact from $x$ to $x'=x+\delta$ and the negative atom at zero to $W^m$ with $W^2=v_1^2-25\delta$. Restore the two high moments by setting $p'=p+\delta A$, $q'=q+\delta B$. With $\xi$ between $x$ and $x'$, the exact system is
\[
 \begin{pmatrix}(x')^s-1&W^j-y^s\\ x'-1&W^m-y\end{pmatrix}
 \binom{A}{B}=
 \binom{-ps\xi^{s-1}+MW^j/\delta}{-p+MW^m/\delta}.
\]
Here $\delta<h^{20}$ since $v_1<17h<\sqrt h$ and $j>m/3$. Also $v_1^j/\delta=200v_1^2/(uj)<10^{-6}$. The interval solve yields $|A|,|B|<10$, preserving the probability weights. The excess over the upper bound at order two, divided by $\delta$, is at most
\[
 A((x')^{2h}-1)+2hp\zeta^{2h-1}+B(W^2-y^{2h})+26M<-1
\]
for $\zeta$ between $x$ and $x'$. The final inequality is checked on all 40 cells. The moment stays positive by $E+b>.069$, $|T_2|<.5h$, $W^2<10^{-5}$ and the weight bounds.

Only the displaced atoms cost residual. Since $F(W^m)\le hu W^j$ and $|f''|<100$ at the moving contact, we obtain
\[
 g_2\le 50h\delta^2+(M+10\delta)hu W^j < H_1-.01D_* .
\]
Indeed $v_1^j-W^j\ge .99(j/2)v_1^{j-2}25\delta$ by Bernoulli's inequality since $25j\delta/(2v_1^2)<.01$. The saving exceeds $.069\cdot.99\cdot25D_*/100$, the curvature costs $.005D_*$ and the weight error is below $10^{-6}D_*$. As $c_1=2v_1 c_2$, the first dual test costs less than $.001D_*$. This proves the first implication.

In units of $D_*$, the net saving for $J_2$ is bounded below by $.069\cdot.99\cdot25/100-.005-10^{-6}>.01$. Subtracting the $J_1$ cost below $.001$ leaves the strict gap stated in Theorem \ref{tie}.

\sub{The opposite side}
For $J_1$ use the weight-only witness of Section 6 at $W=v_1+200v_1^j$. Then $W^j\le(1+400jv_1^{j-1})v_1^j<2v_1^j$ and $W-v_1\ge100W^j$. Thus
\[
 g_1-H_1\le hu(400Mjv_1^{2j-1}+8v_1^{2j})<D_*
\]
by division by $D_*$ and $v_1<17/6000$. For $Z\ge20000\delta$, the second dual test gives $g_2-H_1\ge(200M-11)D_*>D_*$. This completes the proof.\hfill$\square$

\newpage
\sect{Matching the second-order loss}
Keep the notation and hypotheses of Section 12. Put $v_1=T_1$, $\tau_i=c_i/h$, $D_i=h\tau_i^2$ and $k_i=(1-i/j)v_1^i$. Define
\[
 C\binom{a_i}{b_i}=\binom{x^{ih}-1}{y^{ih}-k_i},\quad
 L_i(z)=a_i z^s+b_i z-z^{ih},\quad
 U_i(z)=-\frac{L_i'(z)^2}{2f''(z)}\quad(z=x,y).
\]
The loss coefficient and its normalized difference are
\[
 R_i^0=a_i\frac{i v_1^i}{uj},\quad
 B_i=pU_i(x)-qU_i(y)-M R_i^0,\qquad
 \Gamma=\frac{100}{M}(B_2-4v_1^2 B_1).
\]
Here $p,q,M$ are evaluated at the current noise. The term $R_i^0$ accounts for the displaced atom near zero.

\begin{thm}[Matched loss and location]\label{matched}
On $0\le Z\le20000\delta$, for both low designs,
\[
 \left|g_i-H_1-Mc_i(T_i-v_1^i)+D_i B_i\right|\le h^{10}D_i .
\]
Consequently any low tie in $I$ satisfies
\[
 \boxed{\quad |Z/\delta-\Gamma|\le 2000h^{10},\qquad
                      415<Z/\delta<419 .\quad}
\]
Throughout $I$, order one wins for $Z/\delta\le415$ and order two wins for $Z/\delta\ge419$ in the pairwise comparison.
\end{thm}

\sub{Equalizing the displaced extrema}
Fix $i$ and suppress its subscript on $\tau,k,L,U,R^0$. Divide the residual by $h$ and use
\[
 P=f+\tau L+\tau^2 N,\qquad
 N(z)=A z^s+B z,\qquad C\binom AB=\binom{-U(x)}{R^0-U(y)} .
\]
Write $d_z=-L'(z)/f''(z)$ at the two contacts. The test locations $x'=x+\tau d_x$ and $y'=y+\tau d_y$ have respective values, up to errors at most $10^{16}\tau^3$,
\[
 P(1),\qquad m_0=-\tau k+\tau^2 R^0 .
\]
Indeed the stationary value shift is $\tau^2 U(z)$. Section 12 gives $|d_z|\le2$, $|U(z)|\le8$ and $|A|,|B|\le100$. Also $\tau< h^{900}$ since $v_1<\sqrt h$, $j>m/3$. On the two curvature intervals the absolute values of $f'''$, $L''$, $N'$ and $N''$ are below $10^8$ by differentiating the powers there. Thus the derivatives at the test locations have magnitude below $10^{10}\tau^2$ and the curvatures retain their signs with magnitude at least $1/2$. The remaining shift costs at most $10^{20}\tau^4$. The margins away from the contacts and the monotonicity near 1 follow as in Section 4.

\newpage
\sub{The small atom and an attaining pair up to the remainder}
For $X=z^h\le2v_1$ put $Y=X^i$, $n=j/i$, $u'=u+\tau a_i+\tau^2 A$. The residual differs from $u'Y^n-\tau Y$ by at most $3m(2v_1)^m<h^{30}\tau^2$. Indeed $2v_1\le v_1^{4/5}$, $2j<.676m$ and $\tau>.1v_1^j$. The minimum of this last polynomial-power expression is
\[
 -\tau k (u/u')^{1/(n-1)}=m_0+e,\qquad |e|\le 10^4\tau^3 ,
\]
by Taylor expansion at $u$, since $k/(n-1)=v_1^i/n$. Its value also differs from $m_0$ by at most $10^{20}m^4\tau^3$ whenever $|Y-v_1^i|\le10^6\tau$. In fact its value at $v_1^i$ is $m_0+\tau^2 A v_1^j$, with $v_1^j\le\tau$. The derivative there has magnitude below $10\tau^2$ and the second derivative on this interval is at most $10m^3\tau$, using $(1+10^6\tau/v_1^i)^n<2$. For $X\ge2v_1$ up to $z=.001$ the positive margin in Section 12 absorbs the extra perturbation.

To attain all three moment constraints use $x',y'$ and $W^m$, with $W=Y^{1/i}$. At each trial $Y$ in the preceding interval solve for the two probability weights $p',q'$ to restore the high moments. The coefficient matrix has rows
\[
 ((x')^l-1,W^{ml}-(y')^l),\quad l=s,1 .
\]
Its inverse norm is below 20 by the bound on $C_-$ and a geometric series. In fact $W^j\le2v_1^j\le2\tau$ and each power at the interior points changes by at most $80\tau$. The right-hand discrepancy at the original weights is below $200\tau$, so the weights change by at most $4000\tau$ and stay admissible. The remaining low excess equals $M(T_i-Y)$ up to $13000\tau$ by substitution. Since $|T_i-v_1^i|\le200\tau$ (zero for $i=1$), the endpoint signs are opposite. Continuity gives exact equality for an interior trial.

\sub{The common value}
The dual oscillation is given by $P(1)-m_0$ up to the errors above. The feasible pair attains this same difference to that accuracy and saturates the penalty with the correct signs. Thus both estimates of the normalized optimum differ from the nominal value by at most $h^{10}\tau^2$, since $10^{23}m^4\tau+10h^{30}<h^{10}$. To see the coefficient directly, the first-order contribution to normalized gain is $\tau M(T_i-k)$. At second order the normalized cost is
\[
 N(1)-R^0-\langle D,N\rangle=pU(x)-qU(y)-MR^0 ,
\]
where $D$ is the moved baseline pair. Multiplying by $h$ gives the claimed expansion.

\newpage
\sub{Converting the expansion into a decision}
Since $\tau_1=2v_1\tau_2$ and $\delta=\tau_2/100$, subtraction gives
\[
 \left|\frac{100(g_2-g_1)}{M D_2}-
 \left(\frac Z\delta-\Gamma\right)\right|
 \le \frac{100(1+4v_1^2)}{M}h^{10}<2000h^{10}.
\]
The program \texttt{coef09.py} encloses $\Gamma$ in $(415.03,418.45)$ on 2,560 cells. It evaluates the certified contact jets on 64 equal subintervals of $[0,1/6000]$ in each of the 40 original cells. It uses $14h\le v_1\le17h$ and expands each baseline weight by $10^{-12}$ to include the noise motion, since $4\cdot10^{-6}h^2<10^{-12}$. The expressions use $1/j=h/s$ and are regular at $h=0$. The sign test follows on the expansion strip. Outside it Theorem \ref{tie} supplies the sign. This proves Theorem \ref{matched}.\hfill$\square$

Only positive denominators enter this sign comparison. In particular $M>.069$, $D_2>0$, and $2000h^{10}<.03$ is smaller than either gap between the enclosed range of $\Gamma$ and the thresholds $415,419$. No rounding of a computed difference of optimal radii is involved.

\textbf{Interpretation.} The number $\Gamma$ depends on the actual contact and noise. The interval $(415,419)$ is a uniform envelope for the ratio at a tie, not an assertion that a tie occurs. In particular the improved bound does not count exceptional integers. For the noise coordinate of Section 11, the mean value theorem gives
\[
 \frac{415}{76}\delta(b_e)< b_0-b_e <
 \frac{419}{59}\delta(b_e).
\]
The factor of two between $b$ and the physical noise must still be applied. A pairwise exchange after the central design has overtaken both low designs does not change the optimal triple.

\newpage
\sect{Two common limits and a local existence test}
Use $b=2(\varepsilon-\varepsilon_{\rm contact})$ and let $I$ be as in Section 11. Denote a zero of $Z$ by $b_0$ and an actual low tie by $b_e$. The two points generally differ. We normalize the physical distance using $\delta_0=\delta(b_0)$, which is computable at the scale equality.

\begin{thm}[Location from the scale equality]\label{location}
For every eligible $m\ge6000$ and $b\in I$,
\[
 |\Gamma(b)-\Gamma_\infty-hG_t(d)|\le126000h^2,\qquad
 \Gamma_\infty=418.320332598932996533350303358383\ldots .
\]
If a low tie occurs in $I$, then $b_0\in 2I$ and
\[
 \boxed{\left|\frac{b_0-b_e}{2\delta_0}-L_\infty-hL_t(d)\right|
 \le6300h^2},\qquad L_\infty=3.066946875270863557986240438955\ldots .
\]
Conversely, if $b_0\in I$ and $b_0-7\delta_0\in I$, a unique low tie exists in $I$ and satisfies this bound. The first quantity approaches its limit from below, and the second from above along any unbounded sequence of such ties.
\end{thm}

The first coefficients are affine. The table displays rounded coefficients of $1,d$ respectively. The bounds use their exact definitions below.
\begin{center}
\begin{tabular}{lrr}
\toprule & Intercept & Slope\\\midrule
$G_0$ (Q)&$-14782.797186317$&$-3391.344178311$\\
$G_1$ (P)&$-12315.748047067$&$-3391.344178311$\\
$L_0$ (Q)&$-165.794598626$&$152.420577411$\\
$L_1$ (P)&$-180.241841477$&$152.420577411$\\\bottomrule
\end{tabular}
\end{center}

\sub{A secant formula without subtracting nearby numbers}
For $b=\rho h^2$ in $I$ and $b'=\sigma h^2$ in $2I$ define
\[
 A_i=\frac{P(x^{ih}-1)-Qy^{ih}-1+QT_i(b)}{M(b')},\qquad
 S_{01}=(T_1(b)+T_1(b'))A_1-A_2.
\]
The numerator of $T_i$ and its denominator are affine in noise, so $T_i(b')-T_i(b)=(b'-b)A_i$ exactly. Thus $Z(b)-Z(b')=(b'-b)S_{01}$, including the derivative interpretation on the diagonal. Section 11 gives $59<S_{01}<76$. Write $L=\Gamma(b)/(2S_{01})$. Its denominator includes the conversion to the physical error.

\newpage
\sub{Derivation and uniform errors}
At $h=0$, both $T_i$ vanish, $s=r_*$ and both solves of Section 13 have right side $(0,1)^\top$. With stars denoting values there, $U_*$ the resulting common stationary shift and $Q_*$ the second signed weight derivative, we obtain
\[
 \Gamma_\infty=\frac{100(p_*U_*(x_*)-q_*U_*(y_*))}{M_*},\quad
 S_\infty=\frac{1+Q_*}{M_*},\quad L_\infty=\frac{\Gamma_\infty}{2S_\infty}.
\]
In particular $S_\infty=68.198170625630448562257596744449\ldots$. Each displayed limiting decimal has error below $10^{-30}$. Define $G_t,L_t$ by differentiating $\Gamma,L$ at zero with $d,t,\rho,\sigma$ fixed. Noise motion enters only at order two. The contact derivatives are affine in $d$ by Section 4 and $1/j=h/s$, so both first coefficients are affine and independent of the noise parameters.

\texttt{limit10.py} propagates the Section 4 jets as $a_0+a_1h+a_2h^2+h^3[a_3]$ using interval products and Taylor remainders for logarithm, exponential and inverse. It encloses $\rho,\sigma$ independently by $[-10^{-6},10^{-6}]$ and $[-2\cdot10^{-6},2\cdot10^{-6}]$. The 40 cells give
\[
 \begin{array}{c|rrr}
 &a_1&a_2& |a_3|\\\hline
 \Gamma\ {\rm(Q)}&(-19210,-19100)&(-117000,0)&<51000000\\
 \Gamma\ {\rm(P)}&(-17150,-17040)&(-117000,0)&<51000000\\
 L\ {\rm(both)}&(29,37)&(-6200,-5500)&<300000
 \end{array}
\]
Dividing the two first-order remainders by $h^2$ gives upper bounds $117000+51000000/6000=125500$ and $6200+300000/6000=6250$ in absolute value. The first is rounded up to $126000$.

\sub{Transferring the bounds and proving existence}
For a tie take $b=b_e,b'=b_0$. By Section 13 the distance is below $8\delta(b_e)$. On $2I$, $|(\log\delta)'|\le6m^2$ by Section 11, and $\delta<h^{900}$ by its formula. Therefore $|\delta(b_e)/\delta_0-1|\le96h^{898}$. Theorem \ref{matched} and the secant formula imply that $(b_0-b_e)/(2\delta_0)$ differs from $L$ by less than $h^2$ since $4\cdot96h^{898}+2000h^{10}<h^2$. This proves the stated bounds and their signs.

Conversely put $b=b_0-7\delta_0$. The interval evaluation actually gives $S_{01}>67$ (see the verification log). The same logarithmic bound gives $\delta(b)/\delta_0<1.01$, so $Z(b)/\delta(b)>7\cdot67/1.01>419$. At $b_0$ order one wins. Continuity and Theorem \ref{exchange} now give exactly one exchange. This is a sufficient test and does not establish an infinite sequence of degrees passing it.\hfill$\square$

\newpage
\sect{Integer degrees realizing two changes}
We now distinguish the original interval $I$ from the larger interval
\[
 I^+=\{|b|\le 5\cdot10^{-4}h^2\},\qquad
 \beta=b/h^2=2m^2(\varepsilon-\varepsilon_{\rm contact}).
\]
A low exchange means equality between the two low designs, whether or not either minimizes the radius. Count changes of the optimum in increasing $z=\nu b$, hence in decreasing noise on Q and increasing noise on P.

\begin{thm}[Finite classification]\label{census}
Among eligible integer degrees $6000\le m<10^{300}$ there are no low exchanges in $I$. In $I^+$ exactly seven degrees have a low exchange. At five of them the low exchange precedes the central transition and the optimal triple changes twice. At every other eligible degree the optimum changes once. The smallest degree realizing two changes is
\[
 m=1158743315956282633043049016\qquad{\rm(Q)}.
\]
\end{thm}

\sub{Extending the design comparison}
The moved weights on $2I^+$ differ from the contact weights by at most $.004h^2$. The numerator estimates of Section 11 still imply $14h<T_1<17h$ and $|T_2|<.5h$. The program \texttt{slope11.py} checks the same derivative bounds there. The two low witnesses and the dual polynomial use only these ranges and the unchanged contact and mass margins. Thus Section 11 applies on $I^+$ with the extra room in $2I^+$. For completeness the enclosures of Sections 12--14 also persist. The weight padding $10^{-6}$ in Section 12 suffices. In Section 13 use $10^{-10}$ in place of $10^{-12}$ and in Section 14 take $|\rho|\le .0005$, $|\sigma|\le .001$. The programs \texttt{coef11.py} and \texttt{limit11.py} check the bounds with these replacements.

For designs missing a high order repeat Section 6 with relaxation $10^{-4}h^3$ and cube radius $.011h^2$. The initial discrepancy is below $.00061h^2$ and the inverse norm is below 8. The first step stays below half the radius and the contraction factor stays below $.1$. The grid loss beyond the displacement is at most $(51\cdot .011+.0005)h^2<.57h^2$. This fits both the valley margin $h^2$ after allowing $h^3$ for displacement and the low slack $.07w^k$ since $w>14h$. The residual cost $500h(.011h^2)^2+h^{31}$ is less than $.91\cdot10^{-4}h^4$. With both high orders but no neighbor or low order the original margins absorb $9|b|$.

Outwards the central gain remains zero. Inwards beyond $h^5$ convexity keeps it at least its value at $h^5$, which is at least $7\cdot10^{-9}h^{11}$ by Section 6. This exceeds the uniform low upper bound $2h^{1+m/6}$. Hence the central transition is unchanged and lies in $0<\nu\beta<10^{-6}$ by Section 8.

\newpage
\sub{Exhausting the integer candidates}
At any low exchange Theorem \ref{exchange} gives $|Z(b_e)|\le 6\eta h/j<h^7<h^5$ since $\eta\le h^{60}$ and $j>2000$. The derivative bound implies $|Z(0)|\le (.038+h^3)h^2$. Hence the identity of Section 5 gives
\[
 |m(d-d_t)-C_t(d,h)|\le(.038+h^3)M/L<.004.
\]
The original bounds $10.01<C_t<13.99$ still imply $10<m(d-d_t)<14$. Repeat the two floor-sum computations of Section 5 with symmetric padding $.004$ on $C_t$. Keep every singleton with unequal counts for a direct test. The counts differ by one there, so the upper floor determines the only possible $a$. The two exact summation algorithms agree on all 17,764 terminal blocks.
\begin{center}
\begin{tabular}{lrrrr}
\toprule & Q blocks & P blocks & Q candidates & P candidates\\\midrule
$[6000,10^{200})$ &4571&5389&2&5\\
$[10^{200},10^{300})$ &2971&4833&1&3\\\bottomrule
\end{tabular}
\end{center}

At each candidate evaluate $m^2 Z(\beta h^2)$ by interval arithmetic on the contact branch with moved weights. For $46512$ use the fixed-degree refinement of Section 5. At the four excluded candidates (5, 82, 106 and 266 decimal digits), the left endpoint is below $-h^5$ or the right endpoint exceeds $h^5$ in these scaled units. Monotonicity then excludes a tie, since the scaled value at any tie has magnitude below $h^5$. For each remaining row the endpoints below give values above $h^5$ and below $-h^5$ respectively. Section 11 gives opposite winners there and exactly one tie. The digit count identifies a unique candidate in this list. Exact integers are in \texttt{combined11.csv}.
\begin{center}
\begin{tabular}{crrrl}
\toprule Band&Digits&Lower $\beta$&Upper $\beta$&Optimal sequence\\\midrule
Q&28& $.000366035840$& $.000366035846$&$1,2,c$\\
P&36&$-.000072433408$&$-.000072433402$&$2,1,c$\\
P&91&$-.000225916035$&$-.000225916029$&$2,1,c$\\
P&195&$.000499424330$&$.000499424336$&$2,c$\\
Q&250&$-.000254141255$&$-.000254141249$&$1,c$\\
P&286&$-.000134279128$&$-.000134279122$&$2,1,c$\\
P&294&$-.000370676143$&$-.000370676137$&$2,1,c$\\\bottomrule
\end{tabular}
\end{center}
All brackets lie outside the original interval. The sign of $\nu\beta$ separates five outward exchanges from two inward exchanges after the central transition.\par In the first row $a=j=389924748713455319668854405$. As noise decreases, the added order changes from 1 to 2 and then to $a+1$. This proves Theorem \ref{census}.\hfill$\square$

The finite result realizes the two-change bound. It does not determine whether arbitrarily large degrees realize that bound, or what happens for general noise levels.

\newpage
\sub{Checking the brackets with a quadratic in the noise}
Write $A_i=D(ih)-E$ at contact and $B_i=P(x^{ih}-1)-Qy^{ih}-1$, using the weight derivatives of Section 6. In this paragraph $A_i,B_i$ are local symbols. Put $M=1-q$. Then
\[
 T_i(b)=\frac{A_i+bB_i}{M-Qb},\qquad
 \frac{Z(\beta h^2)}{h^2}=\frac{c_0+c_1\beta+c_2\beta^2}{(M-Q\beta h^2)^2},
\]
\[
 c_0=(MA_2-A_1^2)/h^2,\quad c_1=MB_2-QA_2-2A_1B_1,\quad
 c_2=-h^2(QB_2+B_1^2).
\]
The program \texttt{quad24.py} eliminates the second weight directly and checks the positive mass and negative numerator derivative on the whole window. It shares the contact enclosures with the first computation. For four candidates it excludes an exchange using the endpoint tests and monotonicity of $Z$ from Section 11. For the other seven, rational bisection with interval sign tests gives the following brackets in $\beta$.
\begin{center}
\begin{tabular}{crrr}
\toprule Band&Digits&Left endpoint&Right endpoint\\\midrule
Q&28&0.00036603584373484797&0.00036603584373484798\\
P&36&-0.00007243340578995964&-0.00007243340578995962\\
P&91&-0.00022591603219113641&-0.00022591603219113640\\
P&195&0.00049942433338192685&0.00049942433338192687\\
Q&250&-0.00025414125237586516&-0.00025414125237586514\\
P&286&-0.00013427912514378080&-0.00013427912514378079\\
P&294&-0.00037067614003154881&-0.00037067614003154879\\
\bottomrule
\end{tabular}
\end{center}
Each left endpoint gives $Z/h^2>h^5$ and each right endpoint gives $Z/h^2<-h^5$. The two low designs therefore have opposite strict orderings at the endpoints, by the separation argument in Section 11. These intervals contain both the scale equality and the actual exchange. No identification of the two points is made. Each interval has width at most $2\cdot10^{-20}$ in $\beta$, hence at most $10^{-20}/m^2$ in physical noise. The results and the four exclusion windows are in \texttt{verified24.csv}.

The closest approach to the outer boundary occurs on P at 195 digits. Its entire bracket is more than $5\cdot10^{-7}$ from that boundary. All seven brackets satisfy $|\beta|>10^{-5}$, whereas the central transition satisfies $0<\nu\beta<10^{-6}$. Thus ordering the events requires only their signs and certified margins.
\newpage

\sect{Interpretation and reproducibility}
\small\setlength{\parskip}{2pt}
\sub{What the two transitions measure}
The first comparison asks which third measurement improves a fixed pair. At contact, Theorem \ref{main} bounds the improvement by matching a feasible perturbation of the extremal measures with a polynomial bound on the recovery error. An order that displaces the atom at zero captures nearly the entire gain. The neighboring high order becomes competitive only when the noise level moves away from contact.

The second comparison asks which low order to add. The central transition in Theorem \ref{limit} exists even if that choice is ambiguous. Theorem \ref{exchange} limits the low-order competition to one exchange. In the enlarged window of Theorem \ref{census}, five of the seven ties occur while the low designs are optimal. The other two occur after the central design has taken over. This distinction explains how the common limiting law can coexist with different numbers of changes.

\sub{Limits of the classification}
The finite calculation establishes contact uniqueness on the specified bands for $6000\le m<10^{300}$. The spacing bound in Theorem \ref{gap} restricts possible failures of the separation argument beyond this range. It does not establish that a failure occurs. No assertion of infinitely many two-change degrees is needed for the limit theorem.
Theorem \ref{stable} is local. For example, at $m=46512$ the P design remains optimal when $\varepsilon$ decreases by up to $2.31\cdot10^{-16}$. In the increasing direction, the first switching distance in $\varepsilon$ is approximately $3.84887517\times10^{-27287}$ by Theorem \ref{sharp}. These are offsets from the exact contact level; a rounded noise level cannot resolve them. Counting switches for unrestricted noise remains open.

\sub{Computational evidence}
Run \texttt{replay25.py} and then \texttt{verify25.py} on the same output directory as described in the README. The scripts retain their original version numbers. Starting with only the 45 source files in the computation directory, the replay regenerates 25 reference tables. The script compares them byte for byte after generation. The archived run used Python 3.12.16 and python-flint 0.9.0. The two auxiliary tables produced by the standalone branch diagnostics are recorded separately.

The integer checks test contiguous coverage of both bands over the two adjoining ranges. The separation and exchange calculations use different subdivisions of the same degree ranges. Their respective totals of 12,390 and 17,764 terminal blocks count computational work, not distinct degrees. Both floor-sum algorithms use the same analytic input bounds. Reproduction checks consistency of the calculations and leaves the analytic reduction open to separate review.

\sub{Computational supplement and use of AI}
The companion archive \texttt{QSPACE-RECOVERY-02-P1-v1-Replay.zip} includes the Python programs, reference tables and instructions for the main replay and the separate endpoint check in the appendix. The latter uses the same integer candidates and Arb interval arithmetic.

OpenAI ChatGPT and Codex were used extensively to develop the mathematical arguments, draft and revise proofs, write and run the verification code, check references and prepare the manuscript. The computational tests cover the stated numerical certificates. The proofs have not been formally verified.

\newpage
\sub{Appendix. A direct check of the eleven candidates}
The classification in Section 15 depends on both an integer enumeration and a sign test. Here we check the second step using the original moment equations. We first establish that a root found directly in the contact box must lie on the branch used in the paper.

\sub{Uniqueness in the contact box}
Fix $m,a,t$. For two solutions in the box of Section 4 let $f_1-f_2=A z^s-Bz$. Each $x_i$ maximizes its profile on the common interval $[.025,.031]$, and each $y_i$ minimizes it on $[.46,.50]$, by the curvature bounds. Since $f_i(x_i)=f_i(1)$ and $f_i(y_i)=0$, comparison at $x_1,y_1$ gives
\[
 (f_1-f_2)(x_1)\ge (f_1-f_2)(1),\qquad (f_1-f_2)(y_1)\le 0 .
\]
Comparison at $x_2,y_2$ gives the reverse inequalities. Consequently
\[
 A\frac{1-x_1^s}{1-x_1}\le B\le A\frac{1-x_2^s}{1-x_2},
 \qquad A y_1^{s-1}\le B\le A y_2^{s-1}.
\]
Both fractions are less than one and both powers exceed one. For $A>0$ the second lower bound exceeds the first upper bound. For $A<0$ the first lower bound exceeds the second upper bound. Thus $A=B=0$. Strict curvature fixes both contacts. At fixed contacts the equations at $s,1$ make both weights affine in $E$. The remaining adjacent slack has derivative $-\nu h\kappa\ne0$ by Section 6, so it fixes $E$ uniquely.

\sub{Direct interval solves}
The script \texttt{audit27.py} takes the integer pairs $(m,a)$, bands and proposed endpoints from the two classification tables. It starts from the six-decimal seed in Section 2 and solves the seven equations with separate rows at $r$ and $r+h$. It uses an explicit Jacobian. For the midpoint iterate $v$, let $U$ enclose the inverse Jacobian there and put $\rho=10^{-45}h^3$. For the undivided residual $\Psi$ the script checks
\[
 \|U\Psi(v)\|_\infty<\rho/4,\qquad
 \sup_{\|w-v\|_\infty\le\rho}\|I-U\Psi'(w)\|_\infty<1/2 .
\]
The preconditioned iteration therefore contracts the cube into itself. Each cube lies in the contact box. At each endpoint we solve the two active weight equations afresh and evaluate $Z/h^2$ directly. All 22 magnitudes exceed $h^5$. Four windows have equal endpoint signs and seven have opposite signs. Section 11 supplies monotonicity and the link to the actual exchange. The integer enumeration and the interval arithmetic library remain shared inputs.


\newpage
\begin{thebibliography}{13}\small\raggedright\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\bibitem{pred} A. Sadahiro. Sharp moment requirements for binary prediction with optional batch observations. \href{https://hexagonmath.org/pdf/2612.02659v1}{Hexagon 2612.02659v1} (2026).
\bibitem{states} A. Sadahiro. When three states cease to suffice in noise-adaptive minimax recovery. \href{https://hexagonmath.org/pdf/2612.10152v1}{Hexagon 2612.10152v1} (2026).
\bibitem{ds} H. Dette and K. Schorning. Complete classes of designs for nonlinear regression models and principal representations of moment spaces. \emph{Annals of Statistics} 41 (2013), 1260--1267. \href{https://doi.org/10.1214/13-AOS1108}{doi:10.1214/13-AOS1108}.
\bibitem{bp} D. Bertsimas and I. Popescu. Optimal inequalities in probability theory: a convex optimization approach. \emph{SIAM Journal on Optimization} 15 (2005), 780--804. \href{https://doi.org/10.1137/S1052623401399903}{doi:10.1137/S1052623401399903}.
\bibitem{nr} D. J. Newman and T. J. Rivlin. \href{https://research.ibm.com/publications/approximation-of-monomials-by-lower-degree-polynomials}{Approximation of monomials by lower degree polynomials}. \emph{Aequationes Mathematicae} 14 (1976), 451--455.
\bibitem{wy} Y. Wu and P. Yang. Chebyshev polynomials, moment matching, and optimal estimation of the unseen. \href{https://arxiv.org/abs/1504.01227v2}{arXiv:1504.01227v2} (2016).
\bibitem{km} A. Klivans and R. Meka. Moment-matching polynomials. \href{https://arxiv.org/abs/1301.0820}{arXiv:1301.0820} (2013).
\bibitem{gkk} A. Gollakota, A. R. Klivans and P. K. Kothari. A moment-matching approach to testable learning and a new characterization of Rademacher complexity. \href{https://arxiv.org/abs/2211.13312v2}{arXiv:2211.13312v2} (2026).
\bibitem{ef} M. Ettehad and S. Foucart. Instances of computational optimal recovery: dealing with observation errors. \emph{SIAM/ASA Journal on Uncertainty Quantification} 9 (2021), 1438--1456. \href{https://doi.org/10.1137/20M1328476}{doi:10.1137/20M1328476}.
\bibitem{pn} T. M. Pham Ngoc. Statistical minimax approach of the Hausdorff moment problem. \href{https://arxiv.org/abs/0705.1235v3}{arXiv:0705.1235v3} (2009).
\bibitem{musco} C. Musco, C. Musco, L. Rosenblatt and A. V. Singh. Sharper bounds for Chebyshev moment matching, with applications. \href{https://proceedings.mlr.press/v291/musco25a.html}{COLT 2025, PMLR 291, 4309--4358}.
\bibitem{rz} S. Rosset and J. Zhu. Piecewise linear regularized solution paths. \href{https://arxiv.org/abs/0708.2197}{arXiv:0708.2197} (2007).
\bibitem{bl} T. F. Bloom and J. D. Lichtman. The Bombieri--Pila determinant method. \href{https://arxiv.org/abs/2312.12890v3}{arXiv:2312.12890v3} (2025).
\end{thebibliography}
\end{document}